\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Lead-Time Competitive Ratios of Simple Policies for Perishable Inventory Systems},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Lead-Time Competitive Ratios of Simple Policies for Perishable Inventory Systems}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2027-01-03 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/perishable-inventory-lead-time-competitive-ratios}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/perishable-inventory-lead-time-competitive-ratios/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/perishable-inventory-lead-time-competitive-ratios/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: unreviewed.

\textbf{Date:} 3 January 2027 \ensuremath{\cdot} \textbf{Status:} Unreviewed preprint / frozen verification manuscript

\section{Abstract}\label{abstract}

We bound the worst-case competitive ratios of three standard ordering policies---inventory-position base-stock (\(\mathrm{BS}\)), capped base-stock (\(\mathrm{CBS}\)), and projected-inventory-level (\(\mathrm{PIL}\))---in periodic-review,
single-item, FIFO perishable lost-sales inventory systems with positive replenishment lead time \(L \ge 1\) and finite shelf life \(m \ge 2\). For lost-sales systems (backlogging is untreated), this settles the open question posed in the
concluding remarks of Hu (14 Dec 2026, \texttt{arXiv:2612.23335v1}) regarding whether either policy family of Bu, Gong, and Yin (2026, \emph{Management Science}) retains a constant-factor worst-case guarantee at every positive lead time
when units perish.

From an empty start, compared against unrestricted admissible policies:

\begin{itemize}
\item
  \textbf{(C1) Base-stock fails unboundedly for every \(L \ge 1, m \ge 2\):} \(B_{\mathrm{BS}}(L, m) = +\infty\), even over integer-valued two-point i.i.d. demands and strictly positive costs \((h, p, w) \in (0, \infty)^3\) (under either
  holding-cost convention).
\item
  \textbf{(C2) Capped base-stock fails unboundedly at \((L, m) = (1, 2)\):} \(A_{\mathrm{CBS}}(1, 2) = +\infty\), again even over integer-valued three-point i.i.d. demands and strictly positive costs \((h, p, w) \in (0, \infty)^3\) (under
  either holding-cost convention).
\item
  \textbf{(C3) Projected-inventory-level has a worst-case ratio of order \(L+1\):} Uniformly over all \(L \ge 1\), \(m \ge 2\), finite-mean i.i.d. nonnegative demands, costs \(h \ge 0, p > 0, w \ge 0\), and all admissible (including
  randomized) policies, \[\adjustbox{max width=\linewidth}{$\displaystyle B_{\mathrm{PIL}}(L, m) \le \min\!\left(L + m,\; \frac{L + 1}{1 - e^{-1}}\right),$}\] and across all shelf lives \(m \ge 2\),
  \[\adjustbox{max width=\linewidth}{$\displaystyle L + 1 \;\le\; B_{\mathrm{PIL}}(L) := \sup_{m \ge 2} B_{\mathrm{PIL}}(L, m) \;\le\; \frac{L + 1}{1 - e^{-1}} \;<\; 1.5820\,(L + 1).$}\] The lower bound follows by taking a limit with \(h = 1, p > 0, w > 0\), \(m = (L+1)(L+2)\), and
  two-point i.i.d. demands using exponentially large expiry-to-shortage cost ratios \(w/p\).
\item
  \textbf{(C4) Expiry comparisons.} Let \(e_k(y)\) denote the long-run expiry rate with immediate replenishment to \(y\) and shelf life \(k\). With \(n=L+m\) and \(x=S+L\mu\), the limsup expected expiry rate of \(\mathrm{PIL}(S)\) satisfies
  \(\overline W(S)\le (L+1)e_n(x)\). We also prove \(m e_m(S)\le n e_n(x)\). If \(\mathbb P(0<D<x)=0\), the sharper bound \(m\overline W(S)\le n e_n(x)\) holds as well.
\end{itemize}

The results concern worst-case costs. We do not estimate retail savings. For general demands the sharp expiry multiplier and the leading constant in the competitive ratio remain open.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{1. Introduction and Relation to Prior Work}\label{introduction-and-relation-to-prior-work}

Managing perishable inventory with lost sales and positive replenishment lead times suffers from a severe curse of dimensionality: an optimal policy must track both the age distribution of on-hand inventory and the entire pipeline of
outstanding orders (Fries 1975; Nahmias 1975). Practice and theory therefore focus on simple low-dimensional ordering rules: \textbf{base-stock} \(\mathrm{BS}(S)\) (order up to a fixed inventory position \(S\)), \textbf{capped base-stock}
\(\mathrm{CBS}(S, r)\) (cap each order at \(r\), introduced by Xin 2021), and \textbf{projected-inventory-level} \(\mathrm{PIL}(S)\) (order so that the expected on-hand stock just before the order arrives equals \(S\), introduced for
lost-sales nonperishable systems by van Jaarsveld and Arts 2024 and extended to perishables by Bu, Gong, and Yin 2026).

\subsection{1.1 Literature Positioning}\label{literature-positioning}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Reference & Model & Policy & Guarantee / Status \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Levi et al.~(2008) & \(m=\infty\), \(L \ge 0\), lost sales & Dual-balancing (adaptive) & Factor \(2\) \\
Huh et al.~(2009) & \(m=\infty\), \(L \ge 0\), lost sales & \(\mathrm{BS}(S)\) & Asymptotically optimal as \(p \to \infty\) \\
Goldberg et al.~(2016); Xin \& Goldberg (2016) & \(m=\infty\), \(L \ge 1\), lost sales & Constant-order \(\mathrm{COP}\) & Asymptotically optimal as \(L \to \infty\) (exp. decay) \\
Xin (2021, 2022) & \(m=\infty\), continuous-review Poisson & \(\mathrm{CBS}(S, r)\) & Asymptotic \(1.79\) as \(p, L \to \infty\) \\
Hu (2026, \texttt{arXiv:2610.34576}) & \(m=\infty\), continuous-review Poisson & \(\mathrm{BS}(S)\), \(\mathrm{CBS}(S, r)\) & Uniform \(\sqrt{2}\) for all \(p, L\) (\(1.932\) w/ setup) \\
Chao et al.~(2015) & \(m < \infty\), \(L = 0\), nonstationary & Dual / prop. balancing & Factor \(2\) (indep. stoch. nondec. demand) \\
Chao et al.~(2018) & \(m < \infty\), \(L \ge 1\), capacitated & Prop.-balancing (adaptive) & Parameter-dependent finite guarantee \\
Zhang, Ayer \& White (2023) & \(m < \infty\), \(L = 0\), FIFO & Truncated balancing & Factor \(2\); asymp. optimal as \(p \to \infty\) \\
Bu, Gong \& Chao (2023, 2024) & \(m < \infty\), \(L \ge 0\) & \(\mathrm{BS}(S)\) & Asymp. optimal (\(m\), pop., \(p\), \(w\) large); exact at large \(p\) \\
Bu, Gong \& Yin (2026, \emph{Mgmt. Sci.}) & \(m < \infty\), \(L \ge 1\), general issuing & \(\mathrm{BS}(S)\) vs.~\(\mathrm{PIL}(S)\) & \(\mathrm{PIL}\) asymp. opt. (\(p \to \infty\), unbdd. \(D\)); both (\(N_{\mathrm{pop}} \to \infty\)) \\
Hu (14 Dec 2026, \texttt{arXiv:2612.23335v1}) & \(m < \infty\), \(L = 0\), i.i.d. FIFO & Fixed \(\mathrm{BS}(S)\) & Uniform \(1.543\) for all \(m, D, h>0, p>0, w\ge 0\) \\
\textbf{This paper (C1)} & \(m \ge 2\), \(L \ge 1\), i.i.d. FIFO & \(\mathrm{BS}(S)\) & \textbf{\(B_{\mathrm{BS}}(L, m) = +\infty\)} \(\forall L \ge 1, m \ge 2\) \\
\textbf{This paper (C2)} & \(m = 2\), \(L = 1\), i.i.d. FIFO & \(\mathrm{CBS}(S, r)\) & \textbf{\(A_{\mathrm{CBS}}(1, 2) = +\infty\)} \\
\textbf{This paper (C3)} & \(m \ge 2\), \(L \ge 1\), i.i.d. FIFO & \(\mathrm{PIL}(S)\) & \textbf{\(L + 1 \le B_{\mathrm{PIL}}(L) < 1.5820\,(L + 1)\)} \\
\end{longtable}
}

In Section 8 (\emph{Concluding Remarks}) of \texttt{arXiv:2612.23335v1}, Hu states verbatim: \emph{``We leave open whether either policy of Bu et al.~(2026) keeps a constant-factor guarantee at every positive lead time when units perish.''}
For lost-sales systems (backlogging is not treated here), Claims C1 and C3 settle both halves of this question simultaneously: ordinary base-stock fails to have \emph{any} finite ratio even for fixed \((L, m) = (1, 2)\), whereas
\(\mathrm{PIL}(S)\) has a finite worst-case ratio at every fixed \(L\) that is \textbf{not} uniform in \(L\)---it grows linearly as \(\Theta(L+1)\), uniformly in shelf life \(m \ge 2\). The \(L+1\) window-overlap factor on holding and
shortage costs also parallels the classical lost-sales versus backorder comparison with penalty \(p/(L+1)\) of Janakiraman, Seshadri, and Shanthikumar (2007). Claim C2 further shows that adding an order cap (which preserves a uniform
\(\sqrt{2}\) guarantee in nonperishable continuous review) does not rescue inventory-position control even at \((L, m) = (1, 2)\).

\subsection{1.2 Attribution, Priority Uncertainty, and Practical Scope}\label{attribution-priority-uncertainty-and-practical-scope}

\begin{itemize}
\tightlist
\item
  \textbf{Shared technical tool:} The zero-lead-time form of the disjoint-window FIFO expiry packing identity (Lemma 6.1) is due to Hu (\texttt{arXiv:2612.23335v1}, Proposition 3.1), and our finite-horizon window-length-\((L+m)\) lower
  bound adapts Hu's inequality (5) to positive lead times.
\item
  \textbf{Role of the expiry comparison.} The window in Lemma 6.3 moves one period at a time. Each step charges a possible increase in expiries to a difference of two optimal benchmark values. The differences telescope, so the bound does
  not require splitting a shelf-life packing into separate longer-window packings.
\item
  \textbf{Provisional priority:} Based on literature review through 3 January 2027 (checking Hu 2026 \texttt{arXiv:2612.23335v1}, Hu 2026 \texttt{arXiv:2610.34576}, Bu, Gong, and Yin 2026, Bu, Gong, and Chao 2023/2024, Chao et
  al.~2015/2018, Zhang, Ayer, and White 2023, van Jaarsveld and Arts 2024, Goldberg et al.~2016, Xin and Goldberg 2016, and Xin 2021/2022), to our knowledge no prior published result proves C1, C2, or C3. Unpublished concurrent preprints or
  working papers not indexed by arXiv/search cannot be excluded.
\item
  \textbf{No technological/economic claim:} Our lower-bound families use extreme penalty ratios (\(w/p\) grows exponentially in \(L\) for C3; \(p = \Theta(1/\epsilon)\) or \(\Theta(1/\epsilon^2)\) for C1 and C2). By contrast, on 1,000 real
  grocery demand series from Dingdong (\(m = 3\), \((h, p, w) = (1, 8, 3)\), \(L = 0\)), Hu (2026) finds that the best fixed target averages only \(0.014\%\) extra cost over unrestricted ordering (attaining the exact optimum on 935 series
  on an integer grid, and \(0.022\%\) extra cost on a fitted density). Our results are strictly theoretical competitive-ratio theorems.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{2. Unified Model, Policies, and Structural Lemmas}\label{unified-model-policies-and-structural-lemmas}

We consider a periodic-review, single-item, divisible-quantity, FIFO perishable lost-sales inventory system with replenishment lead time \(L \in \mathbb{Z}_{\ge 1}\) and shelf life \(m \in \mathbb{Z}_{\ge 2}\).

\begin{itemize}
\tightlist
\item
  \textbf{Demand and filtration:} Demands \(D_1, D_2, \dots\) are i.i.d. copies of a nonnegative random variable \(D\) with finite mean \(\mu := \mathbb{E}[D] < \infty\). Let \((\mathcal{F}_t)_{t \ge 0}\) be a filtration such that \(D_t\)
  is \(\mathcal{F}_t\)-measurable and independent of \(\mathcal{F}_{t-1}\) for all \(t \ge 1\) (allowing independent auxiliary randomization in \(\mathcal{F}_t\) accommodates randomized comparison policies).
\item
  \textbf{Empty start and period-\(t\) dynamics (\(t \ge 1\)):} Initial carry-over stock (ordered newest to oldest) is \(\mathbf{i}_1 = (i_{1,1}, \dots, i_{1,m-1}) = \mathbf{0} \in \mathbb{R}_+^{m-1}\), total
  \(I_1 := \|\mathbf{i}_1\|_1 = 0\), and \(q_s = 0\) for all \(s \le 0\). In period \(t \ge 1\):

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    Observing \(\mathcal{F}_{t-1}\), an admissible policy \(\pi\) places an \(\mathcal{F}_{t-1}\)-measurable order \(q_t \ge 0\), arriving in period \(t + L\).
  \item
    Order \(q_{t-L}\) arrives as fresh stock, yielding the post-arrival stock vector (newest to oldest)
    \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbf{y}_t = (y_{t,1}, \dots, y_{t,m}) := (q_{t-L}, i_{t,1}, \dots, i_{t,m-1}) \in \mathbb{R}_+^m, \qquad Y_t := \|\mathbf{y}_t\|_1 = I_t + q_{t-L}.$}\]
  \item
    Demand \(D_t\) is met FIFO (oldest first: \(y_{t,m}, y_{t,m-1}, \dots, y_{t,1}\)), and unmet demand is lost. Define the FIFO-plus-expiry operator \(\Phi_d : \mathbb{R}_+^m \to \mathbb{R}_+^{m-1}\) by
    \[\adjustbox{max width=\linewidth}{$\displaystyle \big(\Phi_d(\mathbf{y})\big)_k := \left(y_k - \left(d - \sum_{j=k+1}^m y_j\right)^+\right)^+ \qquad (1 \le k \le m - 1)$}\] (empty sum \(0\)). Period-\(t\) outcomes are: leftover stock after demand \(H_t := (Y_t - D_t)^+\), lost sales
    \(L_t := (D_t - Y_t)^+\), sales \(\mathrm{sales}_t := D_t - L_t = \min(Y_t, D_t)\), expired units \(E_t := (y_{t,m} - D_t)^+ \le H_t\), and carry-over stock \(\mathbf{i}_{t+1} := \Phi_{D_t}(\mathbf{y}_t)\) with total
    \(I_{t+1} := \|\mathbf{i}_{t+1}\|_1 = H_t - E_t\).
  \end{enumerate}
\item
  \textbf{Costs and conventions:} With unit holding cost \(h \ge 0\), shortage penalty \(p > 0\), and expiry penalty \(w \ge 0\), period-\(t\) cost is \(c_t := h H_t + p L_t + w E_t\). (We explicitly note where the alternative
  surviving-stock holding-cost convention \(c_t^{\mathrm{surv}} := h I_{t+1} + p L_t + w E_t\) applies.) Define
  \[\adjustbox{max width=\linewidth}{$\displaystyle C(\pi) := \limsup_{T \to \infty} \frac{1}{T}\sum_{t=1}^T \mathbb{E}[c_t(\pi)], \qquad C_{\liminf}(\pi) := \liminf_{T \to \infty} \frac{1}{T}\sum_{t=1}^T \mathbb{E}[c_t(\pi)].$}\]
\item
  \textbf{Inventory position and pipeline:} For \(t \ge 1\), let \(P_t := \sum_{j=1}^L q_{t-j}\) be open pipeline stock (including the arriving order \(q_{t-L}\) when convenient, so \(Y_t + \sum_{r=1}^{L-1} q_{t-L+r} = I_t + P_t\) is
  pre-order inventory position) and let \[\adjustbox{max width=\linewidth}{$\displaystyle X_t^{\mathrm{IP}} := I_t + P_t + q_t = Y_t + \sum_{r=1}^L q_{t-L+r}$}\] be the \(\mathcal{F}_{t-1}\)-measurable \textbf{post-order inventory position}. (In Sections 3--4 we also write the
  oldest-to-newest post-order vector \(v^{(t)} := (y_{t,m}, \dots, y_{t,1}, q_{t-L+1}, \dots, q_t) \in \mathbb{R}_+^{L+m}\), whose entries sum to \(X_t^{\mathrm{IP}}\); shifting indices by \(1\) gives an equivalent \(0\)-indexed description
  \(t \ge 0\).)
\item
  \textbf{Three policy families:}

  \begin{itemize}
  \tightlist
  \item
    \textbf{Base-stock \(\mathrm{BS}(S)\)} (\(S \ge 0\)): \(q_t := (S - I_t - P_t)^+\).
  \item
    \textbf{Capped base-stock \(\mathrm{CBS}(S, r)\)} (\(S, r \ge 0\)): \(q_t := \min\!\big(r,\; (S - I_t - P_t)^+\big)\).
  \item
    \textbf{Projected-inventory-level \(\mathrm{PIL}(S)\)} (\(S \ge 0\)): \(q_t := \big(S - \mathbb{E}[I_{t+L} \mid \mathcal{F}_{t-1}]\big)^+\). Because \(I_{t+L}\) depends only on \((\mathbf{i}_t; q_{t-L}, \dots, q_{t-1})\) and
    \((D_t, \dots, D_{t+L-1})\), \(\mathrm{PIL}(S)\) is deterministic, admissible, and well-defined. Any \(S < 0\) produces \(q_t \equiv 0\), identical to \(S = 0\).
  \end{itemize}
\item
  \textbf{Worst-case ratios:} \[\adjustbox{max width=\linewidth}{$\displaystyle B_{\mathrm{BS}}(L, m) := \sup \frac{\inf_{S \ge 0} C(\mathrm{BS}(S))}{\inf_\pi C(\pi)}, \qquad A_{\mathrm{CBS}}(L, m) := \sup \frac{\inf_{S, r \ge 0} C(\mathrm{CBS}(S, r))}{\inf_\pi C(\pi)},$}\]
  \[\adjustbox{max width=\linewidth}{$\displaystyle B_{\mathrm{PIL}}(L, m) := \sup \frac{\inf_{S \ge 0} C(\mathrm{PIL}(S))}{\inf_\pi C_{\liminf}(\pi)}, \qquad B_{\mathrm{PIL}}(L) := \sup_{m \ge 2} B_{\mathrm{PIL}}(L, m),$}\] where suprema range over all finite-mean i.i.d. nonnegative
  demands and admissible cost vectors with \(\inf_\pi C(\pi) > 0\) (and \(\inf_\pi C_{\liminf}(\pi) > 0\) for \(\mathrm{PIL}\); in C3 the inequality \(\inf_{S \ge 0} C(\mathrm{PIL}(S)) \le \Gamma(L, m) C_{\liminf}(\pi)\) also covers
  \(C_{\liminf}(\pi) = 0\)).
\end{itemize}

\subsection{2.1 Shared Structural Lemmas}\label{shared-structural-lemmas}

The following four lemmas apply across the entire paper (all \(L \ge 1, m \ge 2, S \ge 0\), and finite-mean i.i.d. \(D \ge 0\)).

\textbf{Lemma 2.1 (Monotonicity and \(L^1\) Non-Expansiveness of \(\Phi_d\)).} For any \(d, d_1, d_2 \ge 0\) and \(\mathbf{a}, \mathbf{b} \in \mathbb{R}_+^m\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If \(\mathbf{a} \ge \mathbf{b}\) componentwise, then \(\Phi_d(\mathbf{a}) \ge \Phi_d(\mathbf{b})\) and \(0 \le \|\Phi_d(\mathbf{a})\|_1 - \|\Phi_d(\mathbf{b})\|_1 \le \|\mathbf{a}\|_1 - \|\mathbf{b}\|_1\).
\item
  If \(0 \le d_1 \le d_2\), then \(\Phi_{d_1}(\mathbf{a}) \ge \Phi_{d_2}(\mathbf{a})\) and \(0 \le \|\Phi_{d_1}(\mathbf{a})\|_1 - \|\Phi_{d_2}(\mathbf{a})\|_1 \le d_2 - d_1\).
\end{enumerate}

\emph{Proof.} Set \(A_k := \sum_{j=k}^m a_j\), \(B_k := \sum_{j=k}^m b_j\) (\(A_{m+1}=B_{m+1}=0\)). Then \((\Phi_d(\mathbf{a}))_k = (a_k - (d - A_{k+1})^+)^+\) for \(1 \le k \le m-1\) and
\(\|\Phi_d(\mathbf{a})\|_1 = (A_1 - d)^+ - (a_m - d)^+\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  If \(\mathbf{a} \ge \mathbf{b}\), then \(A_{k+1} \ge B_{k+1}\), so \((d - A_{k+1})^+ \le (d - B_{k+1})^+\) and \(\Phi_d(\mathbf{a}) \ge \Phi_d(\mathbf{b})\). Since \(x \mapsto (x - d)^+\) is nondecreasing and \(1\)-Lipschitz and
  \(a_m \ge b_m\), \[\adjustbox{max width=\linewidth}{$\displaystyle 0 \le \|\Phi_d(\mathbf{a})\|_1 - \|\Phi_d(\mathbf{b})\|_1 = \big[(A_1 - d)^+ - (B_1 - d)^+\big] - \big[(a_m - d)^+ - (b_m - d)^+\big] \le A_1 - B_1.$}\]
\item
  If \(0 \le d_1 \le d_2\), then \((d_1 - A_{k+1})^+ \le (d_2 - A_{k+1})^+\), giving \(\Phi_{d_1}(\mathbf{a}) \ge \Phi_{d_2}(\mathbf{a})\). Since \(d \mapsto (A_1 - d)^+\) is nonincreasing and \(1\)-Lipschitz and
  \((a_m - d_1)^+ \ge (a_m - d_2)^+\), \[\adjustbox{max width=\linewidth}{$\displaystyle 0 \le \|\Phi_{d_1}(\mathbf{a})\|_1 - \|\Phi_{d_2}(\mathbf{a})\|_1 = \big[(A_1 - d_1)^+ - (A_1 - d_2)^+\big] - \big[(a_m - d_1)^+ - (a_m - d_2)^+\big] \le d_2 - d_1. \qquad \square$}\]
\end{enumerate}

\textbf{Corollary 2.1 (Multi-Step Propagation).} Fix \(t \ge 1\) and condition on \(\mathcal{F}_{t-1}\) (fixing \(\mathbf{i}_t\) and \(q_{t-L}, \dots, q_{t-1}\)). Viewing trajectories over periods \(t, \dots, t+L-1\) as deterministic
functions of \(\mathbf{d} = (d_0, \dots, d_{L-1}) \in \mathbb{R}_+^L\), if \(\mathbf{d} \le \mathbf{d}'\) componentwise then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\mathbf{i}_{t+j}(\mathbf{d}) \ge \mathbf{i}_{t+j}(\mathbf{d}')\) for all \(0 \le j \le L\), and \(0 \le I_{t+L}(\mathbf{d}) - I_{t+L}(\mathbf{d}') \le \sum_{j=0}^{L-1}(d'_j - d_j)\).
\item
  \(L_{t+j}(\mathbf{d}) \le L_{t+j}(\mathbf{d}')\) for all \(0 \le j \le L - 1\).
\end{enumerate}

\emph{Proof.} By induction on \(j = 0, \dots, L\). Base \(j = 0\) is trivial. Given the claim at \(j < L\), the arriving order \(q_{t+j-L}\) is \(\mathcal{F}_{t-1}\)-measurable, so
\(\mathbf{y}_{t+j}(\mathbf{d}) \ge \mathbf{y}_{t+j}(\mathbf{d}')\) with \(Y_{t+j}(\mathbf{d}) - Y_{t+j}(\mathbf{d}') = I_{t+j}(\mathbf{d}) - I_{t+j}(\mathbf{d}')\). Thus
\(L_{t+j}(\mathbf{d}) = (d_j - Y_{t+j}(\mathbf{d}))^+ \le (d'_j - Y_{t+j}(\mathbf{d}'))^+ = L_{t+j}(\mathbf{d}')\), and applying Lemma 2.1(1) then (2) yields \(\mathbf{i}_{t+j+1}(\mathbf{d}) \ge \mathbf{i}_{t+j+1}(\mathbf{d}')\) and
\(I_{t+j+1}(\mathbf{d}) - I_{t+j+1}(\mathbf{d}') \le (I_{t+j}(\mathbf{d}) - I_{t+j}(\mathbf{d}')) + (d'_j - d_j) \le \sum_{r=0}^j (d'_r - d_r)\). \(\square\)

\textbf{Lemma 2.2 (Non-Overshoot Invariant of \(\mathrm{PIL}(S)\)).} Under \(\mathrm{PIL}(S)\) with \(S \ge 0\) from an empty start, let \(X_t := \mathbb{E}[I_{t+L} \mid \mathcal{F}_{t-1}]\). Then \(X_t \le S\) a.s. for every \(t \ge 1\).
Hence \(q_t = S - X_t \in [0, S]\) a.s. and \(\mathbb{E}[Y_{t+L} \mid \mathcal{F}_{t-1}] = S\) a.s. (so \(\mathbb{E}[Y_r] = S\) for all \(r \ge L + 1\)).

\emph{Proof.} Induction on \(t \ge 1\). At \(t = 1\), \(I_{1+L} = 0\) a.s., so \(X_1 = 0 \le S\). Assuming \(X_t \le S\) a.s., we have \(q_t = S - X_t \in [0, S]\). Condition on \(\mathcal{F}_{t-1}\) and write
\(\mathbf{i}_{t+L}(d_0, \dots, d_{L-1})\) as a function of \((D_t, \dots, D_{t+L-1})\). By Lemma 2.1(1), \(I_{t+L+1} = \|\Phi_{D_{t+L}}(q_t, \mathbf{i}_{t+L})\|_1 \le \|\Phi_{D_{t+L}}(0, \mathbf{i}_{t+L})\|_1 + q_t\). For any nonnegative
\((d_0, \dots, d_L)\), put \(\mathbf{u}^{(0)} := \mathbf{i}_{t+L}(0, d_1, \dots, d_{L-1})\) and \(\mathbf{u}^{(d_L)} := \mathbf{i}_{t+L}(d_L, d_1, \dots, d_{L-1})\). By Corollary 2.1(1),
\(\mathbf{i}_{t+L}(d_0, d_1, \dots, d_{L-1}) \le \mathbf{u}^{(0)}\) and \(\|\mathbf{u}^{(0)}\|_1 - \|\mathbf{u}^{(d_L)}\|_1 \le d_L\), whence \((\|\mathbf{u}^{(0)}\|_1 - d_L)^+ \le \|\mathbf{u}^{(d_L)}\|_1\). Lemma 2.1(1) gives
\[\adjustbox{max width=\linewidth}{$\displaystyle \|\Phi_{d_L}(0, \mathbf{i}_{t+L}(d_0, \dots, d_{L-1}))\|_1 \le \|\Phi_{d_L}(0, \mathbf{u}^{(0)})\|_1 \le (\|\mathbf{u}^{(0)}\|_1 - d_L)^+ \le \|\mathbf{u}^{(d_L)}\|_1 = I_{t+L}(d_L, d_1, \dots, d_{L-1}).$}\] Taking
\(\mathbb{E}[\cdot \mid \mathcal{F}_t]\), since \(\mathbf{d} \mapsto I_{t+L}(\mathbf{d})\) and \(q_t\) are \(\mathcal{F}_{t-1}\)-measurable while \((D_{t+L}, D_{t+1}, \dots, D_{t+L-1})\) is independent of \(\mathcal{F}_t\) with the same law
as \((D_t, \dots, D_{t+L-1})\), we obtain \(X_{t+1} \le X_t + q_t = S\) a.s., and \(\mathbb{E}[Y_{t+L} \mid \mathcal{F}_{t-1}] = X_t + q_t = S\) a.s. \(\square\)

\textbf{Lemma 2.3 (Almost-Sure Cap and Conditional Convex-Order Dominance for \(\mathrm{PIL}(S)\)).} Under \(\mathrm{PIL}(S)\) with \(S \ge 0\), write \(S_k := \sum_{j=1}^k D_j\) for a sum of \(k\) i.i.d. copies of \(D\). For every
\(t \ge 1\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(0 \le I_{t+L} \le Y_{t+L} \le S + L\mu\) a.s.
\item
  For every convex Lipschitz \(g : \mathbb{R} \to \mathbb{R}\), \(\mathbb{E}[g(Y_{t+L}) \mid \mathcal{F}_{t-1}] \le \mathbb{E}[g(S + L\mu - S_L)]\) a.s.
\item
  For every \(r \ge L + 1\), \(\mathbb{E}[L_r] \le \mathbb{E}[(S_{L+1} - (S + L\mu))^+]\) and \(\mathbb{E}[H_r] = S - \mu + \mathbb{E}[L_r]\); for every \(r \ge L + m\), \(\mathbb{E}[E_r] \le \mathbb{E}[((S + L\mu) - S_{L+m})^+]\).
\end{enumerate}

\emph{Proof.} First note the Harris/FKG inequality for independent real variables \(\mathbf{V} = (V_1, \dots, V_L)\): if \(f, g : \mathbb{R}^L \to \mathbb{R}\) are coordinatewise nondecreasing with \(f\) bounded and \(g\) integrable, then
\(\mathrm{Cov}(f(\mathbf{V}), g(\mathbf{V})) \ge 0\) (for \(L=1\), \((f(V_1)-f(V'_1))(g(V_1)-g(V'_1)) \ge 0\) for an i.i.d. copy \(V'_1\); for \(L \ge 2\), induct via the law of total covariance).

Condition on \(\mathcal{F}_{t-1}\) and set \(\mathbf{D} := (D_t, \dots, D_{t+L-1})\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Corollary 2.1(1) gives \(I_{t+L}(\mathbf{0}) - I_{t+L}(\mathbf{D}) \le \sum_{j=0}^{L-1} D_{t+j}\); taking \(\mathbb{E}[\cdot \mid \mathcal{F}_{t-1}]\) gives \(I_{t+L}(\mathbf{0}) - X_t \le L\mu\). By Lemma 2.2,
  \(Y_{t+L} = S - X_t + I_{t+L}(\mathbf{D}) \le S - X_t + I_{t+L}(\mathbf{0}) \le S + L\mu\) a.s.
\item
  Let \(g'_+\) be the bounded nondecreasing right derivative of \(g\). Set \(R(\mathbf{d}) := \sum_{j=0}^{L-1} d_j + I_{t+L}(\mathbf{d})\) (coordinatewise nondecreasing by Corollary 2.1(1), integrable since \(I_{t+L} \le S + L\mu\) and
  \(\mu < \infty\)) and \(Z := S + L\mu - \sum_{j=0}^{L-1} D_{t+j}\). Then \(Z - Y_{t+L} = \mathbb{E}[R(\mathbf{D}) \mid \mathcal{F}_{t-1}] - R(\mathbf{D})\), so convexity gives
  \[\adjustbox{max width=\linewidth}{$\displaystyle g(Z) - g(Y_{t+L}) \ge \big(-g'_+(Y_{t+L}(\mathbf{D}))\big)\big(R(\mathbf{D}) - \mathbb{E}[R(\mathbf{D}) \mid \mathcal{F}_{t-1}]\big).$}\] Since \(\mathbf{d} \mapsto -g'_+(Y_{t+L}(\mathbf{d}))\) is bounded and coordinatewise nondecreasing,
  Harris/FKG yields \(\mathbb{E}[g(Z) \mid \mathcal{F}_{t-1}] - \mathbb{E}[g(Y_{t+L}) \mid \mathcal{F}_{t-1}] \ge 0\).
\item
  Apply (2) to \(g_1(y) := \mathbb{E}[(D - y)^+]\) (using independence of \(D_{t+L}\) from \(\mathcal{F}_{t+L-1}\)) for \(\mathbb{E}[L_r]\), use \(H_r - L_r = Y_r - D_r\) with \(\mathbb{E}[Y_r] = S\) for \(\mathbb{E}[H_r]\), and combine
  Lemma 2.4(4) below with \(g_2(y) := \mathbb{E}[(y - S'_m)^+]\) (\(S'_m := \sum_{u=s}^{s+m-1} D_u\) independent of \(\mathcal{F}_{s-1}\)) for \(\mathbb{E}[E_r]\). \(\square\)
\end{enumerate}

\textbf{Lemma 2.4 (Mass Conservation, IP Identity, and FIFO Expiry Bounds).} For any admissible policy \(\pi\) and any \(t \ge 1\), almost surely:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(H_{t+L} + \sum_{j=0}^{L-1} E_{t+j} - \sum_{j=0}^L L_{t+j} = X_t^{\mathrm{IP}} - \sum_{j=0}^L D_{t+j}\), and \(Y_{t+L} = X_t^{\mathrm{IP}} - \sum_{j=0}^{L-1}(D_{t+j} - L_{t+j} + E_{t+j})\).
\item
  Under \(\mathrm{PIL}(S)\) (\(S \ge 0\)), \(X_t^{\mathrm{IP}} = S + L\mu - \mathbb{E}[\sum_{j=0}^{L-1} L_{t+j} \mid \mathcal{F}_{t-1}] + \mathbb{E}[\sum_{j=0}^{L-1} E_{t+j} \mid \mathcal{F}_{t-1}]\).
\item
  \(\sum_{j=0}^{L+m-1} E_{t+j} \ge \big(X_t^{\mathrm{IP}} - \sum_{j=0}^{L+m-1} D_{t+j}\big)^+\).
\item
  For every \(s \ge 1\), \(E_{s+m-1} \le \big(Y_s - \sum_{u=s}^{s+m-1} D_u\big)^+\).
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\tightlist
\item
  Set \(W_k := Y_{t+k} + \sum_{j=k+1}^L q_{t-L+j}\) for \(0 \le k \le L\). Then \(W_0 = X_t^{\mathrm{IP}}\), \(W_L = Y_{t+L}\), and \(W_{k+1} = W_k - D_{t+k} + L_{t+k} - E_{t+k}\) for \(0 \le k \le L-1\) (using
  \(Y_{t+k+1} = H_{t+k} - E_{t+k} + q_{t+k+1-L}\) and \(H_{t+k} - L_{t+k} = Y_{t+k} - D_{t+k}\)). Telescoping gives both identities (using \(Y_{t+L} = H_{t+L} - L_{t+L} + D_{t+L}\)).
\item
  Take \(\mathbb{E}[\cdot \mid \mathcal{F}_{t-1}]\) in the second identity of (1) and apply Lemma 2.2 (\(\mathbb{E}[Y_{t+L} \mid \mathcal{F}_{t-1}] = S\)).
\item
  For \(0 \le r \le m-1\), define \(W_{L+r} := \sum_{i=r+1}^m y_{t+L+r, i}\) (stock of age \(\ge r+1\); \(W_L = Y_{t+L}\)). Under FIFO, demand \(D_{t+L+r}\) depletes coordinates \(m, \dots, r+1\) before touching \(1, \dots, r\), so for
  \(0 \le r \le m-2\), \(W_{L+r+1} = (W_{L+r} - D_{t+L+r})^+ - E_{t+L+r} \ge W_{L+r} - D_{t+L+r} - E_{t+L+r}\). Together with \(W_{k+1} \ge W_k - D_{t+k} - E_{t+k}\) (\(0 \le k \le L-1\)) and
  \(E_{t+L+m-1} = (W_{L+m-1} - D_{t+L+m-1})^+ \ge W_{L+m-1} - D_{t+L+m-1}\), summing cancels all \(W_k\) (\(k \ge 1\)) and gives \(\sum_{k=0}^{L+m-1} E_{t+k} \ge X_t^{\mathrm{IP}} - \sum_{k=0}^{L+m-1} D_{t+k}\); take \((\cdot)^+\).
\item
  Set \(V_j := \sum_{i=j+1}^m y_{s+j, i}\) (\(0 \le j \le m-1\)). Then \(V_0 = Y_s\) and \(V_{j+1} = (V_j - D_{s+j})^+ - E_{s+j} \le (V_j - D_{s+j})^+\). Since \(((a)^+ - b)^+ = (a - b)^+\) for \(b \ge 0\), induction gives
  \(V_j \le (Y_s - \sum_{u=s}^{s+j-1} D_u)^+\); at \(j = m-1\), \(E_{s+m-1} = (V_{m-1} - D_{s+m-1})^+ \le (Y_s - \sum_{u=s}^{s+m-1} D_u)^+\). \(\square\)
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{3. Main Results}\label{main-results}

This section indexes the four headline claims (\texttt{C1}--\texttt{C4}); the complete proofs appear in Section 3.1 and Sections 4--7.

\subsection{\texorpdfstring{Claim \texttt{C1} (Unboundedness of Base-Stock Policies)}{Claim C1 (Unboundedness of Base-Stock Policies)}}\label{claim-c1-unboundedness-of-base-stock-policies}

In the periodic-review single-item FIFO perishable lost-sales inventory model from an empty start, for every integer lead time \(L \ge 1\) and integer shelf life \(m \ge 2\),
\(B_{\mathrm{BS}}(L, m) := \sup \inf_{S \ge 0} C(\mathrm{BS}(S)) / \inf_\pi C(\pi) = +\infty\), where the supremum ranges over finite-mean i.i.d. nonnegative demands (and already holds over integer-valued two-point demands), costs
\((h, p, w) \in (0, +\infty)^3\) (as well as \(h = 0, w = 1, p > 0\)), and all admissible policies \(\pi\), under either holding-cost convention (per unit left after demand or per surviving unit). Here
\(C(\pi) = \limsup_T \frac{1}{T}\sum_{t=1}^T \mathbb{E}[c_t(\pi)]\) and the lower bound on \(C(\mathrm{BS}(S))\) holds with \(\liminf\) as well.

\subsection{\texorpdfstring{Claim \texttt{C2} (Unboundedness of Capped Base-Stock at \((L, m) = (1, 2)\))}{Claim C2 (Unboundedness of Capped Base-Stock at (L, m) = (1, 2))}}\label{claim-c2-unboundedness-of-capped-base-stock-at-l-m-1-2}

In the periodic-review single-item FIFO perishable lost-sales inventory model from an empty start with lead time \(L = 1\) and shelf life \(m = 2\),
\(A_{\mathrm{CBS}}(1, 2) := \sup \inf_{S \ge 0, r \ge 0} C(\mathrm{CBS}(S, r)) / \inf_\pi C(\pi) = +\infty\), where the supremum ranges over finite-mean i.i.d. nonnegative demands (and already holds over integer-valued three-point demands),
costs \((h, p, w) \in (0, +\infty)^3\) (as well as \(h = 0, w = 1, p > 0\)), and all admissible policies \(\pi\), under either holding-cost convention. Here \(C(\mathrm{CBS}(S, r))\) is bounded below with \(\liminf\) and \(C(\pi)\) above
with \(\limsup\).

\subsection{\texorpdfstring{Claim \texttt{C3} (Sharp Linear-in-\(L\) Competitive Ratio for Projected Inventory
Level)}{Claim C3 (Sharp Linear-in-L Competitive Ratio for Projected Inventory Level)}}\label{claim-c3-sharp-linear-in-l-competitive-ratio-for-projected-inventory-level}

In the empty-start FIFO perishable lost-sales model with finite-mean nonnegative i.i.d. demands, \(h \ge 0, p > 0, w \ge 0\), and holding cost per unit left after demand, let \(B_{\mathrm{PIL}}(L, m)\) be the supremum of
\(\inf_{S \ge 0} C(\mathrm{PIL}(S)) / \inf_\pi C_{\liminf}(\pi)\) over instances with positive denominator, allowing randomized admissible policies. For every integer \(L \ge 1\) and \(m \ge 2\),
\(\inf_{S \ge 0} C(\mathrm{PIL}(S)) \le \min(L + m, \frac{e}{e - 1}(L + 1))\,C_{\liminf}(\pi)\) for every such policy, including when the optimal cost is zero. Thus
\(L + 1 \le B_{\mathrm{PIL}}(L) := \sup_{m \ge 2} B_{\mathrm{PIL}}(L, m) \le \frac{e}{e - 1}(L + 1) < 1.5820\,(L + 1)\). The lower bound follows by a limit with \(h = 1, p, w > 0\), \(m = (L+1)(L+2)\), two-point demands, and extreme
\(w/p\), and also holds with holding cost on surviving units.

\subsection{\texorpdfstring{Claim \texttt{C4} (Sliding-Window and Clear-Stock Expiry Comparisons)}{Claim C4 (Sliding-Window and Clear-Stock Expiry Comparisons)}}\label{claim-c4-sliding-window-and-clear-stock-expiry-comparisons}

For nonnegative i.i.d. demands of finite mean \(\mu\), \(S \ge 0\), \(n = L + m\), and \(x = S + L\mu\), let \(e_k(y)\) be the long-run expected expiry rate under immediate replenishment to \(y\) with shelf life \(k\). From an empty start
with integers \(L \ge 1, m \ge 2\), let \(W_N\) be cumulative expiries of \(\mathrm{PIL}(S)\) through \(N\) and \(\overline{W}(S) = \limsup_N \mathbb{E}[W_N]/N\). For \(N \ge n\), let \(P_d(N, x)\) be the maximum sum of \(x\) minus the
\(n\)-period demand over windows in \([1, N]\) with starts separated by at least \(d\), allowing the empty set. Then \(\mathbb{E}[W_N] \le (1 + \min(L, N - n + 1))\,\mathbb{E}[P_n(N, x)]\) and \(\overline{W}(S) \le (L + 1)\,e_n(x)\). The
immediate-replenishment benchmarks satisfy \(m\,e_m(S) \le n\,e_n(x)\) for all integers \(m \ge 1\) and \(L \ge 0\). In the \(\mathrm{PIL}\) setting above, if \(\mathbb{P}(0 < D < x) = 0\) then \(\mathbb{E}[W_N] \le \mathbb{E}[P_m(N, x)]\)
and \(m\,\overline{W}(S) \le n\,e_n(x)\). The finite comparison with \(P_m\) is equality for \(L = 1\), \(D \in \{0, 1\}\), \(S = \mathbb{P}(D = 0)\).

\subsection{\texorpdfstring{3.1 Theorem 1 (C1): Base-Stock Is Unbounded for Every
\(L \ge 1, m \ge 2\)}{3.1 Theorem 1 (C1): Base-Stock Is Unbounded for Every L \textbackslash ge 1, m \textbackslash ge 2}}\label{theorem-1-c1-base-stock-is-unbounded-for-every-l-ge-1-m-ge-2}

In this section and Section 4 we index periods by \(t \ge 0\) (with empty start \(x_{j,0} = 0\), \(q_{-k} = 0\)) and write the oldest-to-newest post-order vector
\(v^{(t)} := (x_{1,t}, \dots, x_{m,t}, q_{t-L+1}, \dots, q_t) \in \mathbb{R}_+^N\), where \(N := L + m\). Under \(\mathrm{BS}(S)\) from an empty start, induction gives \(\sum_{i=1}^N v_i^{(t)} = S\) and \(q_{t+1} = \mathrm{sales}_t + W_t\)
(writing \(W_t := E_t\) for expired units in Sections 3--4). Define \(\Delta_S := \{v \in \mathbb{R}_+^N : \sum_{i=1}^N v_i = S\}\), and let \(T_d : \Delta_S \to \Delta_S\) be the deterministic \(\mathrm{BS}(S)\) transition under demand
\(d\).

\textbf{Theorem 1 (C1).} \emph{Fix any \(L \ge 1\) and \(m \ge 2\), and set \(N := L + m\). With holding cost \(h = 0\) and expiry cost \(w = 1\), for every \(\delta \in (0, 1/4)\) define}
\[\adjustbox{max width=\linewidth}{$\displaystyle R := 2N^2, \qquad K := \Big\lceil \frac{m(m+\delta)}{\delta} \Big\rceil + 1, \qquad \epsilon := \min\!\left(\frac{1}{2(R+N)},\; \frac{1}{2N(m+1)},\; \frac{\delta^2}{4mN(m+\delta)K}\right), \qquad p := \frac{4N}{\epsilon\delta}.$}\]
\emph{Let \(D_t\) be i.i.d. with \(\mathbb{P}(D_t = 1) = 1 - \epsilon\) and \(\mathbb{P}(D_t = m + \delta) = \epsilon\) (mean \(\mu = 1 + (m - 1 + \delta)\epsilon\)). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{\(\limsup_{T \to \infty} \frac{1}{T}\sum_{t=0}^{T-1} \mathbb{E}[c_t(\mathrm{OPT})] \le \limsup_{T \to \infty} \frac{1}{T}\sum_{t=0}^{T-1} \mathbb{E}[c_t(\mathrm{COP}(1 + \delta/m))] \le \frac{2\delta}{m}\), and
  \(\inf_\pi C_{\liminf}(\pi) > 0\).}
\item
  \emph{For every \(S \ge 0\), \(\liminf_{T \to \infty} \frac{1}{T}\sum_{t=0}^{T-1} \mathbb{E}[c_t(\mathrm{BS}(S))] \ge \frac{1}{2N}\).}
\end{enumerate}

\emph{Consequently, \(B_{\mathrm{BS}}(L, m) \ge \frac{m}{4(L+m)\delta} \to +\infty\) as \(\delta \to 0^+\).}

\textbf{Corollary 1.1 (Strictly positive costs, both holding conventions, integer demands).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Strictly positive \(h > 0\)):} Setting \(h := \frac{\delta}{m(m+\delta)} > 0\) with the same \((D_t, p, w = 1)\) only increases \(C(\mathrm{BS}(S))\), while under \(\mathrm{COP}(1+\delta/m)\) post-demand stock is always
  \(\le m(1+\delta/m) = m + \delta\), adding at most \(h(m+\delta) = \delta/m\) under either holding-cost convention (\(h H_t\) or \(h I_{t+1}\)). Thus \(C(\mathrm{OPT}) \le 3\delta/m\) and
  \(B_{\mathrm{BS}}(L, m) \ge \frac{m}{6(L+m)\delta} \to +\infty\) over \((h, p, w) \in (0, \infty)^3\).
\item
  \emph{(Integer demands and integer comparator orders):} Taking \(\delta = 1/A\) (integer \(A \ge 5\)) and scaling all demands and order quantities by \(mA\) yields integer demands \(D_t \in \{mA, m^2 A + m\}\) for which the
  \textbf{integer-order comparator policy} \(\mathrm{COP}(mA + 1)\) (not claimed optimal---it is strictly an upper bound on \(\mathrm{OPT}\)) achieves the same cost ratio \(\ge \frac{mA}{4(L+m)} \to +\infty\).
\end{enumerate}

\emph{Proof of Theorem 1.} First verify positivity of \(\inf_\pi C_{\liminf}(\pi)\): for any admissible policy \(\pi\) and any period \(t \ge 0\), \(X_t := \sum_{j=1}^m x_{j,t}\) is \(\mathcal{F}_{t-1}\)-measurable and independent of
\((D_t, \dots, D_{t+m-1})\). If \(X_t \le m + \delta/2\), then \(\mathbb{E}[L_t \mid \mathcal{F}_{t-1}] \ge \epsilon\delta/2\). If \(X_t > m + \delta/2\), then on the event \(\{D_t = \dots = D_{t+m-1} = 1\}\) (probability
\((1-\epsilon)^m\)), all \(X_t\) units on hand either serve cumulative demand \(m\) or expire during \(\{t, \dots, t+m-1\}\), so \(\sum_{r=0}^{m-1} W_{t+r} \ge X_t - m > \delta/2\) and hence
\(\mathbb{E}[\sum_{r=0}^{m-1} W_{t+r} \mid \mathcal{F}_{t-1}] \ge (1-\epsilon)^m \delta/2\). Thus \(\mathbb{E}[\sum_{r=0}^{m-1} c_{t+r}] \ge \min(p\epsilon\delta/2,\; (1-\epsilon)^m \delta/2) > 0\) for every \(t \ge 0\), whence
\(\inf_\pi C_{\liminf}(\pi) > 0\).

\textbf{Step 1 (Universal waste lower bound).} For any \(S \ge 0\), each entry \(x_{j,t} \le q_{t-(N-j)}\) and pipeline entries are \(q_{t-(L-1)}, \dots, q_t\), so \(S = \sum_{i=1}^N v_i^{(t)} \le \sum_{r=0}^{N-1} q_{t-r}\). Summing
\(t = 0, \dots, T-1\) gives \(TS \le N \sum_{u=0}^{T-1} q_u\). Using \(q_{t+1} = \mathrm{sales}_t + W_t\), \(q_0 = S\), and \(q_T \ge 0\), \[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{t=0}^{T-1} (\mathrm{sales}_t + W_t) = \sum_{t=1}^T q_t \ge \frac{TS}{N} - S.$}\] Taking
expectations with \(\mathbb{E}[\mathrm{sales}_t] \le \mu\) and letting \(T \to \infty\) yields \(\liminf_{T\to\infty} \frac{1}{T}\sum_{t=0}^{T-1} \mathbb{E}[W_t] \ge (S/N - \mu)^+\).

\textbf{Step 2 (Constant-order upper bound).} Under \(\mathrm{COP}(r)\) with \(r := 1 + \delta/m\), for all \(t \ge L\) we have \(x_{j,t} \le r\) and \(D_t \ge 1\), so \(W_t = (x_{1,t} - D_t)^+ \le r - 1 = \delta/m\). Suppose
\(t \ge L + K\) and \(D_{t-K} = \dots = D_{t-1} = 1\). In each period \(u \in \{t-K, \dots, t-1\}\), \(X_u \ge x_{m,u} = r > 1\), so \(L_u = 0\) and \(X_{u+1} = X_u + \delta/m - W_u\). Under FIFO, if \(W_u > 0\) (i.e., \(x_{1,u} > 1\)),
then slot \(1\) absorbs \(D_u = 1\) completely, leaving slots \(2, \dots, m\) untouched at \(r\) and yielding \(x^{(u+1)} = (r, \dots, r)\), which is fixed under \(D = 1\). Since \(0 \le X_u \le mr = m + \delta\), \(W_u = 0\) can occur at
most \(\lfloor m(m+\delta)/\delta \rfloor \le K - 1\) consecutive times. Hence \(x^{(t)} = (r, \dots, r)\) with \(X_t = m + \delta \ge D_t\), so \(L_t = 0\). Therefore, for \(t \ge L + K\), \(L_t > 0\) requires \(D_t = m + \delta\) and some
\(D_{t-j} = m + \delta\) (\(1 \le j \le K\)). By independence and a union bound, \(\mathbb{E}[L_t] \le (m+\delta) K \epsilon^2\). By choice of \(\epsilon\) and \(p = 4N/(\epsilon\delta)\),
\[\adjustbox{max width=\linewidth}{$\displaystyle C(\mathrm{COP}(r)) \le \frac{\delta}{m} + (m+\delta)K\epsilon^2 p = \frac{\delta}{m} + \frac{4N(m+\delta)K}{\delta}\epsilon \le \frac{2\delta}{m}.$}\]

\textbf{Step 3 (Small \(S \le N + \delta/2\)).} For \(t \ge L\), \(X_t = S - \sum_{k=0}^{L-1} q_{t-k}\) and \(q_{u+1} = \mathrm{sales}_u + W_u \ge D_u - L_u\), so \(\mathbb{E}[X_t] \le S - L\mu + \sum_{k=0}^{L-1} \mathbb{E}[L_{t-k-1}]\). By
independence and Jensen's inequality, \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb{E}[L_t] \ge \epsilon \mathbb{E}[(m + \delta - X_t)^+] \ge \epsilon\!\left(m + \delta + L\mu - S - \sum_{k=0}^{L-1}\mathbb{E}[L_{t-k-1}]\right).$}\] Averaging over \(t = L, \dots, T-1\) gives
\((1 + L\epsilon)\bar{L}_T \ge \frac{T-L}{T}\epsilon(N + \delta - S)\) (using \(\mu > 1\)). Taking \(\liminf_{T\to\infty}\) yields \(\liminf \bar{L}_T \ge \frac{\epsilon\delta}{2(1+L\epsilon)}\), hence
\(C_{\liminf}(\mathrm{BS}(S)) \ge p \frac{\epsilon\delta}{2(1+L\epsilon)} = \frac{2N}{1+L\epsilon} > N > \frac{1}{2N}\).

\textbf{Step 4 (Large \(S > N + 1\)).} By Step 1 and \((m - 1 + \delta)\epsilon < (m+1)\epsilon \le \frac{1}{2N}\), \[\adjustbox{max width=\linewidth}{$\displaystyle C_{\liminf}(\mathrm{BS}(S)) \ge \frac{S}{N} - \mu > \frac{1}{N} - (m - 1 + \delta)\epsilon > \frac{1}{2N}.$}\]

\textbf{Step 5 (Intermediate \(S = N + s\), \(s \in (\delta/2, 1]\)).} Define \(\mathcal{A}_s := \{v \in \Delta_{N+s} : v_i \ge 1\;\forall i\}\).

\begin{itemize}
\tightlist
\item
  \emph{Absorption (\(T_1^{2N^2}(v) \in \mathcal{A}_s\) for all \(v \in \Delta_{N+s}\)):} Let \(A(v) := \{i : v_i \ge 1\}\) and \(K(v) := |A(v)|\). Since \(\sum v_i = N+s > N\), \(K(v) \ge 1\). Under \(T_1\):

  \begin{itemize}
  \tightlist
  \item
    If \(v_1 \ge 1\) (Case 1): \(T_1(v) = (v_2, \dots, v_N, v_1)\) (cyclic shift), \(K\) unchanged.
  \item
    If \(v_1 < 1, \sum_{j=1}^m v_j \ge 1\) (Case 2): let \(k = \min\{r \le m : \sum_{j=1}^r v_j \ge 1\}\) and \(v'_k = v_k - (1 - \sum_{j=1}^{k-1} v_j) \ge 0\). Then \(T_1(v) = (0,\dots,0, v'_k, v_{k+1}, \dots, v_N, 1)\), so
    \(K(T_1(v)) = K(v) + 1\) unless \(v_k \ge 1\) and \(v'_k < 1\), in which case \(K(T_1(v)) = K(v)\), \(1 \notin A(T_1(v))\), slot \(N\) equals \(1\), and every \(j \le N-1\) with \(T_1(v)_j > 1\) has \(T_1(v)_j = v_{j+1} > 1\).
  \item
    If \(\sum_{j=1}^m v_j < 1\) (Case 3): \(T_1(v) = (0,\dots,0, v_{m+1}, \dots, v_N, \sum_{j=1}^m v_j)\), so \(K\) is unchanged, \(1 \notin A(T_1(v))\), slot \(N\) is \(< 1\), and every \(j \le N-1\) with \(T_1(v)_j > 1\) has
    \(T_1(v)_j = v_{j+1} > 1\). Thus \(K\) is nondecreasing. If \(K(v^{(t)}) = K < N\) for \(t = 0, \dots, 2N-2\), Case 1 ends at some \(t_0 \le N-1\) with \(1 \notin A(v^{(t_0)})\). Induction on \(r = 0, \dots, N-1\) shows
    \(1 \notin A(v^{(t_0+r)})\) and \(v^{(t_0+r)}_j > 1 \implies j + r \le N\). At \(r = N-1\), no entry exceeds \(1\), contradicting \(\sum v_j = N + s > N\). Hence \(K\) increases within \(2N-2\) steps, reaching \(\mathcal{A}_s\) within
    \((N-1)(2N-2) < R = 2N^2\) steps. Since \(T_1(\mathcal{A}_s) = \mathcal{A}_s\), \(T_1^R(v) \in \mathcal{A}_s\).
  \end{itemize}
\item
  \emph{Exact collapse (\(T_1^{N-1}(T_{m+\delta}(v)) = (1+s, 1, \dots, 1)\) for all \(v \in \mathcal{A}_s\)):} Write \(v = (1+y_1, \dots, 1+y_N)\) with \(y_i \ge 0\), \(\sum y_i = s \in (0, 1]\), \(Y_{\mathrm{on}} = \sum_{j=1}^m y_j\),
  \(Y_{\mathrm{pipe}} = s - Y_{\mathrm{on}}\), and \(w^{(j)} = T_1^j(T_{m+\delta}(v))\).

  \begin{itemize}
  \tightlist
  \item
    If \(Y_{\mathrm{on}} \le \delta\): \(w^{(0)} = (0,\dots,0, 1+y_{m+1}, \dots, 1+y_N, m+Y_{\mathrm{on}})\). By induction for \(j = 1, \dots, L\) (setting \(a_j = \sum_{r=1}^j y_{m+r} \le s \le 1\)),
    \(w^{(j)} = (0,\dots,0, a_j, 1+y_{m+j+1}, \dots, 1+y_N, m+Y_{\mathrm{on}}, 1,\dots,1)\) with zero waste and \(q=1\). One more \(T_1\) consumes \(Y_{\mathrm{pipe}}\) and \(1-Y_{\mathrm{pipe}}\) to give
    \(w^{(L+1)} = (0,\dots,0, m-1+s, 1,\dots,1)\) (with \(m-2\) leading zeros and \(L+1\) trailing ones).
  \item
    If \(Y_{\mathrm{on}} > \delta\): since \(Y_{\mathrm{on}} \le 1\), \(\sum_{j=1}^{m-1}(1+y_j) \le m < m + \delta < m + Y_{\mathrm{on}}\), so \(w^{(0)} = (0,\dots,0, Y_{\mathrm{on}}-\delta, 1+y_{m+1}, \dots, 1+y_N, m+\delta)\). Induction
    with \(b_j = Y_{\mathrm{on}} - \delta + \sum_{r=1}^j y_{m+r} \in (0, 1)\) for \(j = 0, \dots, L\) and one more \(T_1\) gives the identical \(w^{(L+1)} = (0,\dots,0, m-1+s, 1,\dots,1)\). Finally, \(m - 2\) more steps of \(T_1\) decrement
    the lump by \(1\) each time and append \(1\) at slot \(N\), yielding \(w^{(N-1)} = (1+s, 1, \dots, 1)\).
  \end{itemize}
\item
  \emph{Lower bound:} For \(t \ge R + N + 1\) and \(K_t := \lfloor (t - R - 1)/N \rfloor \ge 1\), the events
  \[\adjustbox{max width=\linewidth}{$\displaystyle F_{t,j} := \{D_{t-jN-R-1} = \dots = D_{t-jN-2} = 1,\; D_{t-jN-1} = m+\delta,\; D_{t-jN} = \dots = D_{t-1} = 1\} \qquad (1 \le j \le K_t)$}\] are pairwise disjoint (uniquely identifying the last spike before \(t\)), independent of \(D_t\),
  and satisfy \(v^{(t)} = T_1^{(j-1)N+1}(1+s, 1, \dots, 1) = (1, \dots, 1, 1+s)\). Because \(L \ge 1\), slot \(N\) lies in the pipeline, so \(X_t = m\) and \(L_t = \delta\) when \(D_t = m+\delta\). Using \(1 - (1-\epsilon)^N \le N\epsilon\)
  and \((1-\epsilon)^{R+N} \ge 1 - (R+N)\epsilon \ge 1/2\),
  \[\adjustbox{max width=\linewidth}{$\displaystyle \liminf_{t \to \infty} \mathbb{P}(v^{(t)} = (1,\dots,1,1+s)) \ge \lim_{t\to\infty} \sum_{j=1}^{K_t} \epsilon(1-\epsilon)^{R+jN} = \frac{\epsilon(1-\epsilon)^{R+N}}{1-(1-\epsilon)^N} \ge \frac{1}{2N}.$}\] Hence
  \(\liminf_{T\to\infty} \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[L_t] \ge \frac{\epsilon\delta}{2N}\), so \(C_{\liminf}(\mathrm{BS}(S)) \ge p\frac{\epsilon\delta}{2N} = 2 > \frac{1}{2N}\).
\end{itemize}

Combining Steps 2--5 proves Theorem 1. \(\square\)

\emph{Remark (Fixed-\((h, w)\) lower bound).} The proof of Theorem 1 sends \(h/w \to 0\). A complementary result (established by an exact stationary distribution on \(\Omega_K^{\mathrm{FIFO}} = \{v \in \{0, 1\}^N : \sum v_i = K\}\) for
\(D_t \sim \mathrm{Bernoulli}(\alpha)\) and exact piecewise-linear lumping on \(S \in [0, L+1)\)) shows that for every \textbf{fixed} \((h, w) \in \mathbb{R}_+^2\) with positive effective cost (\(w + mh > 0\) under \(h H_t\), or
\(w + (m-1)h > 0\) under \(h I_{t+1}\)---including pure holding cost \(w = 0, h > 0\)), \(B_{\mathrm{BS}}(L, m) \ge \frac{m(L+1)}{L+m}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{\texorpdfstring{4. Theorem 2 (C2): Capped Base-Stock Is Unbounded at \((L, m) = (1, 2)\)}{4. Theorem 2 (C2): Capped Base-Stock Is Unbounded at (L, m) = (1, 2)}}\label{theorem-2-c2-capped-base-stock-is-unbounded-at-l-m-1-2}

For \(L = 1, m = 2\), on-hand stock is \((x_{1,t}, x_{2,t})\) with \(Y_t = x_{1,t} + x_{2,t}\), \(x_{2,t+1} = q_t\), and post-order inventory position \(J_t := Y_t + q_t\). Under \(\mathrm{CBS}(S, r)\) from an empty start, induction gives
\(0 \le x_{1,t}, x_{2,t}, q_t \le r\) and \(Y_t \le J_t \le S\) for all \(t \ge 0\).

\textbf{Theorem 2 (C2).} \emph{Let \(L = 1\), \(m = 2\), \(h = 0\), \(w = 1\). For every integer \(M \ge 10\), set}
\[\adjustbox{max width=\linewidth}{$\displaystyle \alpha := \frac{1}{500 M^2}, \qquad \delta := \alpha, \qquad \epsilon := \frac{\alpha^2}{24 M}, \qquad p := \frac{\alpha}{\epsilon^2},$}\] \emph{and let \(D_t\) be i.i.d. taking values \(0\) (prob. \(\alpha\)), \(1\) (prob.
\(1 - \alpha - \epsilon\)), and \(2 + \delta\) (prob. \(\epsilon\)). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{For the admissible recovery policy \(\pi^*\) defined by \(q_t^{\pi^*} = 2 + \delta\) if \(Y_t < 2 + \delta\) and \(q_t^{\pi^*} = 1 + \delta/2\) otherwise,
  \(\limsup_{T\to\infty} \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[c_t(\pi^*)] \le 4\alpha\), and \(\inf_\pi C_{\liminf}(\pi) > 0\).}
\item
  \emph{For every \(S, r \ge 0\), \(\liminf_{T\to\infty} \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[c_t(\mathrm{CBS}(S, r))] \ge 2M\alpha\).}
\end{enumerate}

\emph{Consequently, \(A_{\mathrm{CBS}}(1, 2) \ge \frac{M}{2} \to +\infty\) as \(M \to \infty\).}

\textbf{Corollary 2.1.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Setting \(h := \alpha/5 > 0\) only increases \(C(\mathrm{CBS}(S, r))\), while under \(\pi^*\) we have \(q_t \le 2 + \delta\) and \(Y_t \le 4 + 2\delta < 5\), adding at most \(5h = \alpha\) under either holding-cost convention
  (\(h H_t\) or \(h I_{t+1}\)). Thus \(A_{\mathrm{CBS}}(1, 2) \ge \frac{2}{5}M \to +\infty\) over \((h, p, w) \in (0, \infty)^3\).}
\item
  \emph{Scaling demands and orders by \(1000 M^2\) gives integer demands \(D_t \in \{0, 1000 M^2, 2000 M^2 + 2\}\) and integer comparator orders \(q_t^{\pi^*} \in \{1000 M^2 + 1, 2000 M^2 + 2\}\) with the same ratio \(\ge M/2\).}
\end{enumerate}

\emph{Proof of Theorem 2.} Note \(\alpha = \delta \le 1/50000\), \(\epsilon < \alpha / 10^7\), and \(\mu = 1 - \alpha + (1+\delta)\epsilon < 1\). First, \(\inf_\pi C_{\liminf}(\pi) > 0\): for any \(\pi\) and \(t \ge 0\), if \(Y_t \le 1\)
then \(\mathbb{E}[L_t \mid \mathcal{F}_{t-1}] \ge \epsilon(1+\delta)\); if \(Y_t > 1\) then either \(x_{1,t} > 1/2\) (\(\mathbb{E}[W_t \mid \mathcal{F}_{t-1}] \ge \alpha/2\)) or \(x_{2,t} > 1/2\)
(\(\mathbb{E}[W_{t+1} \mid \mathcal{F}_{t-1}] \ge \mathbb{P}(D_t = D_{t+1} = 0)/2 = \alpha^2/2\)). Thus \(\mathbb{E}[c_t + c_{t+1}] \ge \min(p\epsilon(1+\delta), \alpha^2/2) > 0\).

\textbf{Step 1 (Comparator \(\pi^*\)).} Under \(\pi^*\), \(q_u \in [1+\delta/2, 2+\delta]\) for all \(u \ge 0\), so \(x_{2,t} \in [1+\delta/2, 2+\delta]\) (\(t \ge 1\)) and \(x_{1,t} \le 2+\delta\) (\(t \ge 2\)). For every \(t \ge 2\),
\(Y_t < 2+\delta \implies D_{t-1} = 2+\delta\): if \(D_{t-1} \in \{0, 1\}\), then either \(Y_{t-1} < 2+\delta\) (so \(x_{2,t} = q_{t-1} = 2+\delta\)) or \(Y_{t-1} \ge 2+\delta\) (so \(x_{2,t} = 1+\delta/2\), and either
\(x_{1,t-1} \ge D_{t-1}\) giving \(x_{1,t} = x_{2,t-1} \ge 1+\delta/2\), or \(x_{1,t-1} < D_{t-1}\) giving \(x_{1,t} = Y_{t-1} - D_{t-1} \ge 1+\delta\); in both cases \(Y_t \ge 2+\delta\)). Hence for \(t \ge 2\), \(L_t > 0\) forces
\(D_{t-1} = D_t = 2+\delta\) and \(L_t \le D_t - x_{2,t} \le 1+\delta/2\), so \(\mathbb{E}[L_t] \le (1+\delta/2)\epsilon^2 \le 2\epsilon^2\). For \(t \ge 4\), on \(\{D_{t-3} \le 1\}\) we have \(Y_{t-2} \ge 2+\delta\), hence
\(x_{1,t} \le q_{t-2} = 1+\delta/2\), so \(\mathbb{E}[W_t] \le \alpha(1+\delta/2) + (1-\alpha-\epsilon)(\delta/2) + (2+\delta)\epsilon \le 2\alpha\). Thus \(\mathbb{E}[W_t + pL_t] \le 2\alpha + 2\alpha = 4\alpha\) for all \(t \ge 4\),
proving (1).

\textbf{Step 2 (Case 1: \(S > 3 + 6M\alpha\) and \(r > 1 + 7M\alpha\)).} Set \(a := 1 + 2M\alpha\), so \(r > a\) and \(S > 3a\). For every \(t \ge 2\), either \(q_t = r > a\) or \(J_t = S\), in which case
\(q_{t-2} + q_{t-1} + q_t \ge J_t = S > 3a\). Greedily partitioning \(\{0, \dots, T-1\}\) from right to left (emitting \(\{u\}\) if \(q_u \ge a\), else \(\{u-2, u-1, u\}\)) covers \(\{2, \dots, T-1\}\) with average \(\ge a\), so
\(\sum_{t=0}^{T-1} q_t \ge (T-2)a\). Conservation gives \(\sum_{t=0}^{T-1}(\mathrm{sales}_t + W_t) \ge \sum_{t=0}^{T-1} q_t - J_{T-1} \ge (T-2)a - 3r\). Using \(\mathbb{E}[\mathrm{sales}_t] \le \mu < 1\),
\(\liminf_{T\to\infty} \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[W_t] \ge a - \mu > 2M\alpha\).

\textbf{Step 3 (Case 2: \(r \le 1 + 7M\alpha\)).} Set \(\gamma := 7M\alpha = 7/(500M)\) and \(K_0 := \lfloor 1/(4\gamma) \rfloor \ge 1/(30M\alpha)\) (since \(M \ge 10\)). Always \(Y_u \le 2r \le 2 + 2\gamma\). For \(t \ge K_0 + 1\) and
\(1 \le j \le K_0\), on the event \(G_{t,j} := \{D_{t-j} = 2+\delta,\; D_{t-j+1} = \dots = D_{t-1} = 1\}\):

\begin{itemize}
\tightlist
\item
  at \(u = t - j + 1\), \(x_{1,u} \le (Y_{t-j} - 2 - \delta)^+ \le 2\gamma\) and \(x_{2,u} \le 1+\gamma\), so \(Y_u \le 1 + 3\gamma\);
\item
  each subsequent \(D = 1\) gives \(Y_{u+1} \le (Y_u - 1)^+ + 1 + \gamma\), so by induction \(Y_{t-j+i} \le 1 + (i+2)\gamma\) for \(1 \le i \le j\). Hence \(Y_t \le 1 + (K_0+2)\gamma \le 5/4 + 2\gamma < 3/2\), so \(L_t > 1/2\) when
  \(D_t = 2+\delta\). The events \(G_{t,j}\) are pairwise disjoint and independent of \(D_t\), with \((1-\alpha-\epsilon)^{j-1} \ge 1 - 2\alpha K_0 > 1/2\), so
  \(\mathbb{P}(Y_t < 3/2) \ge \frac{1}{2} K_0 \epsilon \ge \frac{\epsilon}{60M\alpha}\). Thus
  \(\liminf \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[pL_t] \ge p \cdot \frac{1}{2}\epsilon \cdot \frac{\epsilon}{60M\alpha} = \frac{1}{120M} = \frac{25}{6}M\alpha > 4M\alpha\).
\end{itemize}

\textbf{Step 4 (Case 3: \(S \le 3 + \delta/2\)).} For \(t \ge 2\), if \(D_{t-1} = 1\), then either \(Y_{t-1} < 1 \le 2 + \delta/2\) or \(Y_t = J_{t-1} - 1 - W_{t-1} \le S - 1 \le 2 + \delta/2\). Hence
\(\mathbb{P}(Y_{t-1} \le 2+\delta/2) + \mathbb{P}(Y_t \le 2+\delta/2) \ge 1 - \alpha - \epsilon \ge 1/2\). Since \(\mathbb{E}[L_u] \ge (\epsilon\delta/2)\mathbb{P}(Y_u \le 2+\delta/2)\), averaging yields
\(\liminf \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[L_t] \ge \epsilon\delta/8\), so \(\liminf \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[pL_t] \ge \frac{\alpha\delta}{8\epsilon} = 3M > 2M\alpha\).

\textbf{Step 5 (Case 4: \(S = 3 + s\) with \(s \in (\delta/2, 6M\alpha]\) and \(r = 1 + \beta\) with \(\beta > 7M\alpha\)).} Note \(0 < s < 1/4\) and \(\beta > s\). Set \(\Delta_{3+s} := \{v \in \mathbb{R}_+^3 : v_1+v_2+v_3 = 3+s\}\),
\(\mathcal{A}_s := \{v \in \Delta_{3+s} : v_i \ge 1\}\), and \(R := 2\lceil 4/\beta \rceil + 8\).

\begin{itemize}
\tightlist
\item
  \emph{Absorption into \(\mathcal{A}_s\) under \(R\) consecutive \(D = 1\):} Let \(U_t := S - J_t \ge 0\). Under \(D_t = 1\), \(U_{t+1} = (U_t + \mathrm{sales}_t + W_t - r)^+\). If \(x_{1,t} \le 1\), then
  \(\mathrm{sales}_t + W_t - r \le 1 - r = -\beta\); if \(x_{1,t} > 1\), then \(\mathrm{sales}_t + W_t - r = x_{1,t} - r \le 0\). Thus \(U_{t+1} \le U_t\). If \(U_t, U_{t+1} > 0\), then \(q_t = q_{t+1} = r\), so
  \(x_{1,t+1} = J_{t+1} - 2r < S - 2r = 1 + s - 2\beta < 1\), giving \(U_{t+2} \le (U_t - \beta)^+\). Across \(R_1 := 2\lceil 4/\beta \rceil\) steps, \(U_{R_1}\) must hit \(0\) (else \(U_{R_1} \le (3+s - 4)^+ = 0\)), so
  \(v^{(t)} \in \Delta_{3+s}\) for all \(t \ge R_1\). For \(t \ge R_1\), let \(K(v) := |\{i : v_i \ge 1\}| \in \{1, 2, 3\}\). Under \(D = 1\): (1) if \(v_1 \ge 1\), cyclic shift preserves \(K\); (2) if \(v_1 < 1, v_1+v_2 \ge 1\),
  \(v' = (v_1+v_2-1, v_3, 1)\), so \(K\) increases unless \(v_2 \ge 1\) and \(v_1+v_2-1 < 1\) (leaving \(v'_1 < 1, v'_2 = v_3, v'_3 = 1\)); (3) if \(v_1+v_2 < 1\), \(v' = (0, v_3, v_1+v_2)\) (leaving \(K=1, v'_1=0, v'_2 > 1, v'_3 < 1\)). If
  \(K < 3\), Case 1 ends in \(t_0 \le 2\) steps with \(v_1 < 1\); two more non-increasing steps yield \(v'_1 < 1, v'_2 \le 1, v'_3 = 1\), contradicting \(\sum v'_i = 3+s > 3\). Thus \(K\) increases within \(4\) steps, so
  \(v^{(R)} \in \mathcal{A}_s\).
\item
  \emph{\(\{0, 1\}\)-invariance of the 3-cycle and exact collapse:} For any state in \(\{(1+s, 1, 1), (1, 1, 1+s), (1, 1+s, 1)\}\) and any \(d \in \{0, 1\}\), \(x_1 \ge 1 \ge d\) and \(x_1 \le 1+s < 1+\beta = r\), so one step yields the
  exact cyclic left shift. Next, from any \(v = (1+y_1, 1+y_2, 1+y_3) \in \mathcal{A}_s\) (\(y_i \ge 0, \sum y_i = s\)), set \(a_0 := (y_1+y_2-\delta)^+ \in [0, s]\) and \(c(v) := a_0 + y_3 \in [0, s]\). Applying \(D_0 = 2+\delta\) empties
  slot \(1\) and gives \((x_{1,1}, x_{2,1}) = (a_0, 1+y_3)\), \(Y_1 = 1+c(v)\), \(q_1 = \min(1+\beta, 2+s-c(v))\).

  \begin{itemize}
  \tightlist
  \item
    \emph{Branch A (\(\beta \ge 1+s-c(v)\)):} \(q_1 = 2+s-c(v)\). Under \((D_1, D_2) = (1, 1)\): \(v^{(2)} = (c(v), 2+s-c(v), 1)\) and \(v^{(3)} = (1+s, 1, 1)\).
  \item
    \emph{Branch B (\(\beta < 1+s-c(v)\)):} \(q_1 = 1+\beta\), with \(s < \beta < 1+s-y_3 \le 1+s\). Under \((D_1, D_2, D_3, D_4, D_5) = (0, 1, 1, 1, 1)\): \(v^{(2)} = (1+y_3, 1+\beta, 1+s-y_3-\beta)\),
    \(v^{(3)} = (1+\beta, 1+s-y_3-\beta, 1+y_3)\), \(v^{(4)} = (1+s-y_3-\beta, 1+y_3, 1+\beta)\), \(v^{(5)} = (1+s-\beta, 1+\beta, 1)\), and \(v^{(6)} = (1+s, 1, 1)\).
  \end{itemize}
\item
  \emph{Probability bound:} Notice \((R+4)(\alpha+\epsilon) \le (\frac{8}{7M\alpha} + 14)(2\alpha) = \frac{16}{7M} + 28\alpha < 1/2\), so \((1-\alpha-\epsilon)^{R+4} > 1/2\). For \(t \ge R + 7\) and
  \(K_t := \lfloor (t - R - 1)/3 \rfloor \ge 2\), for each \(j \in \{2, \dots, K_t\}\) set \(u := t - 3j - 1 \ge R\) and \(A_{t,j} := \{D_{u-R} = \dots = D_{u-1} = 1\} \in \mathcal{F}_{u-1}\) (which forces \(v^{(u)} \in \mathcal{A}_s\)).
  Partition \(A_{t,j}\) into \(A_{t,j}^{\mathrm{A}} := A_{t,j} \cap \{\beta \ge 1+s-c(v^{(u)})\}\) and \(A_{t,j}^{\mathrm{B}} := A_{t,j} \cap \{\beta < 1+s-c(v^{(u)})\}\), and let \[\adjustbox{max width=\linewidth}{$\displaystyle \begin{aligned}
  F_{t,j} := &\big(A_{t,j}^{\mathrm{A}} \cap \{D_u = 2+\delta,\; D_{u+1}=D_{u+2}=1,\; D_{u+3}, \dots, D_{t-1} \in \{0,1\}\}\big) \\
  &\cup \big(A_{t,j}^{\mathrm{B}} \cap \{D_u = 2+\delta,\; D_{u+1}=0,\; D_{u+2}=\dots=D_{u+5}=1,\; D_{u+6}, \dots, D_{t-1} \in \{0,1\}\}\big).
  \end{aligned}$}\] On both branches, \(v^{(t)} = (1, 1, 1+s)\) (since \(3j-2 \equiv 3j-5 \equiv 1 \pmod 3\)). The \(F_{t,j}\) are pairwise disjoint (\(u = \max\{i < t : D_i = 2+\delta\}\)), independent of \(D_t\), and since
  \((1-\epsilon)^3 > 1/2 > \alpha(1-\alpha-\epsilon)^2\), we have \(\mathbb{P}(F_{t,j}) \ge \alpha(1-\alpha-\epsilon)^{R+4} \epsilon(1-\epsilon)^{3j-5}\). Summing over \(j = 2, \dots, K_t\) and letting \(t \to \infty\) (with
  \(1-(1-\epsilon)^3 \le 3\epsilon\)) gives \(\liminf_{t\to\infty} \mathbb{P}(v^{(t)} = (1,1,1+s)) \ge \alpha \cdot \frac{1}{2} \cdot \frac{1}{2} \cdot \frac{1}{3} = \frac{\alpha}{12}\). When \(D_t = 2+\delta\), \(Y_t = 2\) gives
  \(L_t = \delta\), so \(\liminf \frac{1}{T}\sum_{t=0}^{T-1}\mathbb{E}[pL_t] \ge p\frac{\alpha\epsilon\delta}{12} = \frac{\alpha^2\delta}{12\epsilon} = 2M\alpha\).
\end{itemize}

Combining Steps 1--5 proves Theorem 2. \(\square\)

\emph{Remark (Scope limit).} Extending \(A_{\mathrm{CBS}}(L, m) = +\infty\) to all \(L \ge 1, m \ge 2\) is not proved here; Claim C2 covers \((L, m) = (1, 2)\) only.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{\texorpdfstring{5. Theorem 3 (C3 Lower Bound): \(B_{\mathrm{PIL}}(L) \ge L + 1\)}{5. Theorem 3 (C3 Lower Bound): B\_\{\textbackslash mathrm\{PIL\}\}(L) \textbackslash ge L + 1}}\label{theorem-3-c3-lower-bound-b_mathrmpill-ge-l-1}

For every integer \(L \ge 1\) and \(\eta \in (0, 1/4]\), define the instance \(\mathcal{I}(L, \eta)\) (using the \(t \ge 1\) convention of Section 2):

\begin{itemize}
\tightlist
\item
  \(M := L + 3\), \(m := (L+1)(L+2)\) (so \(L + m = (L+1)M - 1\)),
\item
  two-point i.i.d. demand \(D \in \{1, M\}\) with \(\mathbb{P}(D = 1) = \delta := \frac{\eta}{4(L+2)^3(L+3)}\) and \(\mu = M - \delta(M-1)\),
\item
  costs \(h := 1\), \(p := \frac{m(L+1)}{\eta} = \frac{(L+1)^2(L+2)}{\eta}\), and \(w := \frac{p}{c_0}\), where \(c_0 := \frac{3\eta(1-\delta)^L \delta^{L+m+1}}{4(2L+m+1)} > 0\).
\end{itemize}

\textbf{Theorem 3 (C3 Lower Bound).} \emph{For every \(L \ge 1\) and \(\eta \in (0, 1/4]\), the instance \(\mathcal{I}(L, \eta)\) satisfies \(\inf_\pi C_{\liminf}(\pi) > 0\) and}
\[\adjustbox{max width=\linewidth}{$\displaystyle \frac{\inf_{S \ge 0} C_{\liminf}(\mathrm{PIL}(S))}{\inf_\pi C(\pi)} \;\ge\; \frac{1 - 2\eta}{1 + 2\eta}\,(L + 1).$}\] \emph{In particular, taking \(\eta \to 0^+\) yields \(B_{\mathrm{PIL}}(L) \ge L + 1\) for every \(L \ge 1\) (already
\(\ge 2\) at \(L = 1\), strictly exceeding Hu's \(L = 0\) guarantee of \(1.543\)), and setting \(\eta = 1/10\) yields ratio \(\ge \frac{2}{3}(L+1) \to \infty\).}

\begin{quote}
\textbf{Magnitude caveat on \(w/p\):} Because \(c_0\) contains \(\delta^{L+m+1}\) with \(m = (L+1)(L+2)\), the expiry-to-shortage penalty ratio \(w/p = 1/c_0\) is astronomically large: approximately \(10^{31}\) at \((L=1, \eta=0.1)\),
\(10^{64}\) at \((L=2, \eta=0.1)\), and \(10^{1647}\) at \((L=14, \eta=0.1)\) (where the proven lower bound reaches \(10\)). Nothing in Theorem 3 covers bounded \(w/p\). Under the surviving-stock holding-cost convention \(h I_{t+1}\),
positivity \(\inf_\pi C_{\liminf}(\pi) > 0\) uses \(w > 0\) (which holds with \(w = p/c_0 \gg h\)), while all remaining inequalities drop \(h H_t \ge 0\) and use \(E_t \equiv 0\) for the comparator policy \(\pi^*\).
\end{quote}

\emph{Proof.} Set \(\varepsilon := L\delta(L+1)M\). Direct algebra for all \(L \ge 1, \eta \in (0, 1/4]\) verifies:
\[\adjustbox{max width=\linewidth}{$\displaystyle \delta(M-1) < \eta, \quad L\delta(M-1) < \frac{\eta}{4}, \quad L(L+1)\delta(M-1) < \frac{\eta}{4} < \frac{1}{2}, \quad (L+1)\varepsilon < \frac{\eta}{4},$}\]
\[\adjustbox{max width=\linewidth}{$\displaystyle (L+1)(3L+2)M\delta < \eta, \quad (1-\delta)^L \ge 1 - L\delta > \frac{3}{4} > 3\eta\delta^{L+m}, \quad \frac{\delta^{L+m}}{2(L+m)} > c_0.$}\] Positivity of \(\inf_\pi C_{\liminf}(\pi)\) follows from
\(\mathbb{E}[h(y-D)^+ + p(D-y)^+] \ge \min(h, p)\mathbb{E}[|y-D|] \ge \delta(M-1) > 0\) (since \(D\)'s median is \(M\)).

\textbf{Part A (Upper bound via \(\pi^* := \mathrm{CBS}(B, M)\) with \(B := L + m = (L+1)M - 1\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Integrality and \(X_t^{\mathrm{IP}} \le B\):} Induction on \(t \ge 1\) shows \(\mathbf{i}_t \in \mathbb{Z}_+^{m-1}\), \(q_t \in \{0, \dots, M\}\), and \(X_t^{\mathrm{IP}} \le B\) (base \(t=1\): \(q_1 = M \le B\); step: if
  \(L_{t-1} > 0\) then \(I_t = 0\) and \(P_t \le LM = B-(M-1) \le B-3\), else \(I_t + P_t = X_{t-1}^{\mathrm{IP}} - D_{t-1} - E_{t-1} \le B - 1\)).
\item
  \emph{Cap \(Y_s \le m\) and zero expiry \(E_s = 0\):} For \(s = t+L\): if no lost sales occurred on \([t, t+L-1]\), Lemma 2.4(1) gives \(Y_{t+L} \le B - L = m\); else letting \(k\) be the last lost-sales offset in \(\{0, \dots, L-1\}\),
  \(I_{t+k+1} = 0\) gives \(Y_{t+L} \le (L-k)M - (L-1-k) \le L(M-1)+1 = m - (M-2) < m\). For \(s \ge m\), Lemma 2.4(4) gives \(E_s \le (Y_{s-m+1} - m)^+ = 0\) a.s.
\item
  \emph{Cost bound:} For \(v \ge 2L+2\), let \(\mathcal{E}_v := \{D_u = M \;\forall u \in [v-2L-1, v+L]\}\), so \(\mathbb{P}(\mathcal{E}_v^c) \le (3L+2)\delta\). On \(\mathcal{E}_v\), applying Lemma 2.4(1) from \(t_0 = v-2L-1\) gives
  \(H_{v-L-1} - \sum_{j=0}^L L_{t_0+j} \le B - (L+1)M = -1\), so some \(u \in [v-2L, v-L]\) has \(I_u = 0\). Since \(q_{r-L} \le M = D_r\), induction keeps \(I_r = 0\) on \([v-L, v]\) and gives \(L_{v+j} = M - q_{v+j-L}\)
  (\(0 \le j \le L\)). Because \(B - P_r \ge M - 1\), each \(q_r \in \{M-1, M\}\) on \([v-L, v]\), and if some \(q_{r_1} = M-1\) then \(P_{r_2} \le LM - 1\) forces \(q_{r_2} = M\) for all \(r_2 \in [r_1+1, v]\). Hence
  \(\sum_{j=0}^L L_{v+j} \le 1\) on \(\mathcal{E}_v\), giving \(\mathbb{E}[\sum_{j=0}^L L_{v+j}] \le 1 + (L+1)(3L+2)M\delta < 1 + \eta\). Averaging yields
  \(\limsup_{N\to\infty} \frac{1}{N}\sum_{t=1}^N \mathbb{E}[L_t] \le \frac{1+\eta}{L+1}\). With \(h H_t \le m = \frac{\eta}{L+1}p\) and \(E_t \equiv 0\), \(\inf_\pi C(\pi) \le C(\pi^*) \le \frac{1+2\eta}{L+1}p\).
\end{enumerate}

\textbf{Part B (Uniform lower bound \(C_{\liminf}(\mathrm{PIL}(S)) \ge (1-2\eta)p\) for all \(S \ge 0\)).}

\begin{itemize}
\tightlist
\item
  \emph{Case 1 (\(0 \le S \le M - 1 + \eta\)):} For \(r \ge L+1\), Lemma 2.2 gives \(\mathbb{E}[L_r] \ge \mu - S \ge 1 - \eta - \delta(M-1) > 1 - 2\eta\), so \(C_{\liminf}(\mathrm{PIL}(S)) \ge (1-2\eta)p\).
\item
  \emph{Case 2 (\(M - 1 + \eta < S \le M\)):} For any reachable \(\mathcal{F}_{s-1}\)-state \(\omega\), write \(L_{\mathrm{sum}}(\omega; \mathbf{d}) := \sum_{j=0}^{L-1} L_{s+j}(\omega; \mathbf{d})\),
  \(E_{\mathrm{sum}}(\omega; \mathbf{d}) := \sum_{j=0}^{L-1} E_{s+j}(\omega; \mathbf{d})\), and \(\mathbf{M} := (M,\dots,M) \in \{1, M\}^L\).

  \begin{itemize}
  \tightlist
  \item
    \emph{Claim A:} If \(L_{\mathrm{sum}}(\omega; \mathbf{M}) = 0\), then Corollary 2.1(2) gives \(L_{s+j}(\omega; \mathbf{d}) = 0\) for all \(\mathbf{d} \in \{1, M\}^L\), so Lemma 2.4(2) gives
    \(X_s^{\mathrm{IP}}(\omega) \ge S + L\mu > (M-1+\eta) + LM - \eta/4 = (L+m) + \frac{3}{4}\eta\). On \(\{D_s = \dots = D_{s+L+m-1} = 1\}\) (prob. \(\delta^{L+m}\)), Lemma 2.4(3) gives \(\sum_{j=0}^{L+m-1} E_{s+j} \ge \frac{3}{4}\eta\),
    so \(\mathbb{E}[\sum_{j=0}^{L+m-1} E_{s+j} \mid \mathcal{F}_{s-1}=\omega] \ge \frac{3}{4}\eta\delta^{L+m}\).
  \item
    \emph{Claim B:} If \(L_{\mathrm{sum}}(\omega; \mathbf{M}) > 0\), then since \(q_r \le S \le M\) a.s. (Lemma 2.2), once \(I_{s+j_0+1}(\omega; \mathbf{M}) = 0\) it remains \(0\) through \(I_{s+L}(\omega; \mathbf{M}) = 0\). Since
    \(I_{s+L} \le S + L\mu \le (L+1)M\) a.s. (Lemma 2.3(1)) and \(\mathbb{P}(\mathbf{D} \ne \mathbf{M}) \le L\delta\), we get \(\mathbb{E}[I_{s+L} \mid \mathcal{F}_{s-1}=\omega] \le \varepsilon\) and \(q_s(\omega) \ge S - \varepsilon\). Now
    fix \(t \ge L+1\) and condition on \(\omega_0\) at \(\mathcal{F}_{t-1}\). Let \(\mathcal{M}_k := \{D_t = \dots = D_{t+k-1} = M\}\) and \(\omega_k\) be the deterministic state reached at \(t+k\) along \(\mathcal{M}_k\).
  \item
    \emph{Sub-case 2a:} Some \(k \in \{0,\dots,L\}\) has \(L_{\mathrm{sum}}(\omega_k; \mathbf{M}) = 0\). At the smallest \(k^*\), Claim A yields
    \(\mathbb{E}[\sum_{j=0}^{2L+m} E_{t+j} \mid \omega_0] \ge (1-\delta)^L \cdot \frac{3}{4}\eta\delta^{L+m} > \frac{3}{4}\eta(1-\delta)^L\delta^{L+m+1}\).
  \item
    \emph{Sub-case 2b:} All \(k \in \{0,\dots,L\}\) have \(L_{\mathrm{sum}}(\omega_k; \mathbf{M}) > 0\). By Claim B, on \(\mathcal{M}_L\) we have \(q_{t+k} \ge S - \varepsilon\) (\(0 \le k \le L\)). Let
    \(\mathcal{A} := \mathcal{M}_L \cap \{D_{t+L} = 1\}\) (prob. \((1-\delta)^L\delta\)), transitioning to state \(\omega^*\) at \(s^* := t+L+1\).

    \begin{itemize}
    \tightlist
    \item
      \emph{(i)} If \(E_{t+L}(\omega_L; 1) \ge 1/4\): on \(\mathcal{A}\), expiry \(\ge 1/4\), giving \(\ge \frac{1}{4}(1-\delta)^L\delta \ge \frac{3}{4}\eta(1-\delta)^L\delta^{L+m+1}\).
    \item
      \emph{(ii)} If \(E_{\mathrm{sum}}(\omega^*; \mathbf{M}) \ge 1/4\): on \(\mathcal{A} \cap \{D_{s^*}=\dots=D_{s^*+L-1}=M\}\), expiry \(\ge 1/4\), giving
      \(\ge \frac{1}{4}(1-\delta)^{2L}\delta > \frac{3}{4}\eta(1-\delta)^L\delta^{L+m+1}\).
    \item
      \emph{(iii)} If both are \(< 1/4\): on \(\mathcal{A}\), \(Y_{t+L} \ge q_t \ge S - \varepsilon > 1\), so \(I_{s^*} = Y_{t+L} - 1 - E_{t+L} > S - 1 - \varepsilon - 1/4\). Inducting on \(k = 0, \dots, L-1\) along
      \((D_{s^*},\dots,D_{s^*+L-1}) = \mathbf{M}\) with \(A_k := (S - 1 - \varepsilon - 1/4) + k(S - \varepsilon - M) - \sum_{j=0}^{k-1} E_{s^*+j}(\omega^*; \mathbf{M})\) gives
      \[\adjustbox{max width=\linewidth}{$\displaystyle Y_{s^*+k}(\omega^*; \mathbf{M}) - M > A_k + (S-\varepsilon-M) \ge (L+1)S - LM - 1 - (L+1)\varepsilon - \frac{1}{2} > \frac{1}{2} + \Big(L+\frac{3}{4}\Big)\eta > \frac{1}{2},$}\] hence \(L_{\mathrm{sum}}(\omega^*; \mathbf{M}) = 0\) and
      \(I_{s^*+k+1} > A_{k+1}\). Claim A at \(s^*\) then gives \(\mathbb{E}[\sum_{j=0}^{2L+m} E_{t+j} \mid \omega_0] \ge \frac{3}{4}\eta(1-\delta)^L\delta^{L+m+1}\). Averaging over \(t\) yields
      \(\liminf_{N\to\infty} \frac{1}{N}\sum_{r=1}^N \mathbb{E}[E_r] \ge c_0\), so \(C_{\liminf}(\mathrm{PIL}(S)) \ge w c_0 = p > (1-2\eta)p\).
    \end{itemize}
  \end{itemize}
\item
  \emph{Case 3 (\(S > M\)):} Lemma 2.3(3) gives \(\mathbb{E}[L_r] \le ((L+1)M - M - L\mu)^+ = L\delta(M-1)\) for all \(r \ge L+1\). Lemma 2.4(2) then gives
  \(\mathbb{E}[X_t^{\mathrm{IP}}] \ge S + L\mu - L^2\delta(M-1) > (L+m) + 1 - L(L+1)\delta(M-1) > (L+m) + 1/2\). Applying Lemma 2.4(3) on \(\{D_t=\dots=D_{t+L+m-1}=1\}\) and Jensen's inequality gives
  \(\mathbb{E}[\sum_{j=0}^{L+m-1} E_{t+j}] > \frac{1}{2}\delta^{L+m}\), so \(C_{\liminf}(\mathrm{PIL}(S)) \ge w \frac{\delta^{L+m}}{2(L+m)} > w c_0 = p > (1-2\eta)p\).
\end{itemize}

Combining Parts A and B proves Theorem 3. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{\texorpdfstring{6. Theorem 4 (C3 Upper Bound): Linear-in-\(L\) Guarantee for
\(\mathrm{PIL}(S)\)}{6. Theorem 4 (C3 Upper Bound): Linear-in-L Guarantee for \textbackslash mathrm\{PIL\}(S)}}\label{theorem-4-c3-upper-bound-linear-in-l-guarantee-for-mathrmpils}

\textbf{Theorem 4 (C3 Upper Bound).} \emph{For every integer \(L \ge 1\) and \(m \ge 2\), define} \[\adjustbox{max width=\linewidth}{$\displaystyle \Gamma(L,m):=\min\{L+m,\ C_*(L+1)\},\qquad C_*:=\frac{1}{1-e^{-1}}=\frac{e}{e-1}<1.5820.$}\] \emph{Then for every finite-mean i.i.d.
nonnegative demand \(D\), all costs \(h \ge 0, p > 0, w \ge 0\), and every admissible (including randomized) policy \(\pi\),}
\[\adjustbox{max width=\linewidth}{$\displaystyle \inf_{S \ge 0} C(\mathrm{PIL}(S)) \;\le\; \Gamma(L, m) \cdot C_{\liminf}(\pi) \;\le\; C_*(L + 1) \cdot C_{\liminf}(\pi).$}\] \emph{Consequently,
\(B_{\mathrm{PIL}}(L) = \sup_{m \ge 2} B_{\mathrm{PIL}}(L, m) \le \frac{L+1}{1 - e^{-1}} < 1.5820\,(L + 1)\) for all \(L \ge 1\) (in particular \(B_{\mathrm{PIL}}(1, 2) \le 3\), \(B_{\mathrm{PIL}}(1) < 3.1640\),
\(B_{\mathrm{PIL}}(2) < 4.7460\)).}

\subsection{\texorpdfstring{6.1 Small-Shelf-Life Bound \(B_{\mathrm{PIL}}(L, m) \le L + m\)}{6.1 Small-Shelf-Life Bound B\_\{\textbackslash mathrm\{PIL\}\}(L, m) \textbackslash le L + m}}\label{small-shelf-life-bound-b_mathrmpill-m-le-l-m}

Define \(G(x) := h\,\mathbb{E}[(x - S_{L+1})^+] + p\,\mathbb{E}[(S_{L+1} - x)^+]\) and \(\Phi(x) := G(x) + w\,\mathbb{E}[(x - S_{L+m})^+]\) for \(x \ge 0\). For any \(x \ge 0\), setting \(S(x) := (x - L\mu)^+\) gives
\[\adjustbox{max width=\linewidth}{$\displaystyle \inf_{S \ge 0} C(\mathrm{PIL}(S)) \le C(\mathrm{PIL}(S(x))) \le \Phi(x). \tag{6.1}$}\] Indeed, if \(x \le L\mu\) then \(S(x) = 0\) and \(C(\mathrm{PIL}(0)) = p\mu \le p((L+1)\mu - x) \le G(x) \le \Phi(x)\); if \(x > L\mu\), Lemma 2.3(3)
gives \(\mathbb{E}[L_r] \le \mathbb{E}[(S_{L+1}-x)^+]\), \(\mathbb{E}[H_r] = S(x) - \mu + \mathbb{E}[L_r] \le \mathbb{E}[(x - S_{L+1})^+]\), and \(\mathbb{E}[E_r] \le \mathbb{E}[(x - S_{L+m})^+]\) for all \(r \ge L + m\), and averaging
gives (6.1).

For any admissible policy \(\pi\) and \(N > L+m\), let \(M := N - L - m + 1\). Since \(X_t^{\mathrm{IP}}\) is \(\mathcal{F}_{t-1}\)-measurable, applying (6.1) at \(x = X_t^{\mathrm{IP}}\), using Lemma 2.4(1),(3) and \(E_r \le H_r\), and
summing over \(t = 1, \dots, M\) yields \[\adjustbox{max width=\linewidth}{$\displaystyle M \cdot \inf_{S \ge 0} C(\mathrm{PIL}(S)) \le (L+1)\sum_{r=1}^N \mathbb{E}[h H_r + p L_r] + (L+m)\sum_{r=1}^N \mathbb{E}[w E_r] \le (L+m)\sum_{r=1}^N \mathbb{E}[c_r(\pi)].$}\] Dividing by \(M\) and
taking \(\liminf_{N \to \infty}\) gives \(B_{\mathrm{PIL}}(L, m) \le L + m\).

When \(w=0\), the first term alone gives a ratio at most \(L+1\) for that cost class.

\subsection{6.2 Expiry Packing and Sliding-Window Comparison}\label{expiry-packing-and-sliding-window-comparison}

\textbf{Lemma 6.1 (FIFO Exact Max-Packing Identity; cf.~Hu 2026, \texttt{arXiv:2612.23335v1}, Prop. 3.1).} Under any admissible policy \(\pi\) starting empty, let \(W_N := \sum_{t=1}^N E_t\) (\(W_0 := 0\)). For every \(N \ge 0\),
\[\adjustbox{max width=\linewidth}{$\displaystyle W_N \;=\; \max_{\substack{L+1 \le r_1 < \dots < r_k \le N - m + 1 \\ r_{i+1} - r_i \ge m}} \sum_{i=1}^k \left(Y_{r_i} - \sum_{u=r_i}^{r_i + m - 1} D_u\right)$}\] (including the empty packing \(k = 0\) with value \(0\)).

\emph{Proof.} Set \(U_{t,j} := \sum_{i=j}^m y_{t,i}\) (\(1 \le j \le m\)), \(U_{t,m+1} := 0\), and \(A_{t,j} := U_{t,j} + W_{t-1}\). The FIFO recursion \(U_{t+1,j+1} = (U_{t,j} - D_t)^+ - E_t\) becomes
\(A_{t+1,j} = \max(A_{t,j-1} - D_t, W_{t-1})\) (\(2 \le j \le m+1\)), with \(A_{t+1,m+1} = W_t\). Unrolling from empty start gives \(W_t = 0\) for \(1 \le t \le m-1\) and, for \(t \ge m\) (since \(W_{t-1} \ge \dots \ge W_{t-m}\) and
\(D_u \ge 0\)), \[\adjustbox{max width=\linewidth}{$\displaystyle W_t = \max\!\left(W_{t-1},\; W_{t-m} + Y_{t-m+1} - \sum_{u=t-m+1}^t D_u\right).$}\] This is precisely the dynamic program for the stated \(m\)-separated max-packing; since \(Y_r = 0\) for \(r \le L\), dropping indices
\(r_i \le L\) never decreases the sum. \(\square\)

\textbf{Lemma 6.2 (Adapted Interval-Packing Lower Bound; cf.~Hu 2026, ineq. (5)).} Fix \(n \ge 1\) and \(x \ge 0\). For finite \(B \subseteq \mathbb{Z}_{\ge 1}\), let
\[\adjustbox{max width=\linewidth}{$\displaystyle W_n^{\mathrm{start}}(B; x) := \max_{\substack{\mathcal{S} \subseteq B \\ s' - s \ge n\;\forall s < s' \in \mathcal{S}}} \sum_{s \in \mathcal{S}} \left(x - \sum_{u=s}^{s+n-1} D_u\right), \qquad f_n(k; x) := \mathbb{E}\big[W_n^{\mathrm{start}}([1, k]; x)\big].$}\]
Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(f_n(\cdot; x)\) is subadditive with \(0 \le f_n(k; x) \le kx\), so \(e_n(x) := \lim_{k\to\infty} f_n(k; x)/k = \inf_{k \ge 1} f_n(k; x)/k \in [0, x]\) exists and is nondecreasing in \(x\). With immediate replenishment to \(x\), every
  post-arrival level equals \(x\). The recursion of Lemma 6.1 applies starting at period one, giving expected cumulative expiries \(f_n(N-n+1;x)\) for \(N\ge n\). For \(n=1\) this follows directly from \(E_t=(x-D_t)^+\). Thus \(e_n(x)\) is
  the long-run expected expiry rate of this benchmark.
\item
  For every \(M \ge 1\) and every adapted random subset \(A \subseteq \{1, \dots, M\}\) (\(\{t \in A\} \in \mathcal{F}_{t-1}\)), \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb{E}\!\left[W_n^{\mathrm{start}}(A; x)\right] \;\ge\; e_n(x)\sum_{t=1}^M \mathbb{P}(t \in A).$}\]
\end{enumerate}

\emph{Proof.} (1) Splitting any packing at \(k_1\) gives subadditivity, and Fekete's lemma yields \(e_n(x)\).

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Fix \(K \ge 1\), put \(B_t := (A \cap [1, t]) \cup [t+1, M+K]\) and \(Q_t := W_n^{\mathrm{start}}(B_t; x)\) (\(0 \le t \le M\)). Then \(\mathbb{E}[Q_0] = f_n(M+K; x)\) and
  \(\mathbb{E}[Q_M] \le \mathbb{E}[W_n^{\mathrm{start}}(A; x)] + f_n(K; x)\). For each \(t \in \{1,\dots,M\}\): if \(t \in A\), \(Q_{t-1} = Q_t\); if \(t \notin A\), splitting packings of \(B_{t-1} = B_t \cup \{t\}\) into those touching
  \([t-n+1, t-1]\) (max value \(Y\), identical for \(B_{t-1}, B_t\)) and those avoiding it gives \[\adjustbox{max width=\linewidth}{$\displaystyle Q_{t-1} - Q_t \le \mathbf{1}_{\{t \notin A\}} \Big(W_n^{\mathrm{start}}([t, M+K]; x) - W_n^{\mathrm{start}}([t+1, M+K]; x)\Big).$}\] Because
  \(\{t \notin A\} \in \mathcal{F}_{t-1}\) is independent of \((D_t, D_{t+1}, \dots)\), taking expectations and summing over \(t = 1, \dots, M\) yields
  \[\adjustbox{max width=\linewidth}{$\displaystyle f_n(M+K; x) - f_n(K; x) - \mathbb{E}[W_n^{\mathrm{start}}(A; x)] \le \sum_{t=1}^M \mathbb{P}(t \notin A)\big(f_n(M+K-t+1; x) - f_n(M+K-t; x)\big).$}\] Averaging over \(K = 1, \dots, R\) and letting \(R \to \infty\) (using
  \(f_n(k; x)/k \to e_n(x)\)) cancels \(M e_n(x)\) and proves (2). \(\square\)
\end{enumerate}

\textbf{Lemma 6.3 (Sliding-window comparison, C4).} Let \(n=L+m\), \(x=S+L\mu\) and \(T=N-n+1\) for \(N\ge n\). For \(\mathrm{PIL}(S)\) from an empty start, \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb E W_N \le (1+\min\{L,T\}) f_n(T;x),\qquad
\overline W(S):=\limsup_{N\to\infty}\frac{\mathbb E W_N}{N}\le (L+1)e_n(x).$}\]

\emph{Proof.} Write \(w_0(t)=x-\sum_{u=t}^{t+n-1}D_u\) and \(V(a)=W_n^{\mathrm{start}}([a,T];x)\), zero for \(a>T\). Splice the realized expiries through period \(r\) to a packing starting strictly after \(r\). Set
\[\adjustbox{max width=\linewidth}{$\displaystyle F(r)=W_r+V(r+1),\qquad R_t=\max_{t\le r\le t+n-1} F(r)\quad (0\le t\le T).$}\] No unit can expire before period \(n\). Thus \(R_0=V(1)\) by monotonicity of \(V\), while \(R_T=W_N\) by monotonicity of \(W\). All terms are integrable by Lemma
2.3(1).

For \(1\le t\le T\), the only new candidate is \(F(t+n-1)\). If \(E_{t+n-1}=0\), it cannot beat \(F(t+n-2)\) in the preceding window. Otherwise the second branch of the recursion in Lemma 6.1 must attain the maximum, so
\[\adjustbox{max width=\linewidth}{$\displaystyle W_{t+n-1}-W_{t+L-1}=Y_{t+L}-\sum_{u=t+L}^{t+n-1}D_u.$}\] Comparing the new candidate to \(F(t+L-1)\), also in the preceding window, gives in both cases \[\adjustbox{max width=\linewidth}{$\displaystyle R_t-R_{t-1}\le (Y_{t+L}-C_t)^+,\qquad C_t=V(t+L)-V(t+n)+\sum_{u=t+L}^{t+n-1}D_u.$}\]
Only demands from \(t+L\) onward enter \(C_t\). It is independent of \(\mathcal F_{t+L-1}\), which contains both \(Y_{t+L}\) and \(Z_t=x-\sum_{u=t}^{t+L-1}D_u\). Apply Lemma 2.3(2) with the deterministic convex 1-Lipschitz function
\(g(y)=\mathbb E[(y-C_t)^+]\). This gives \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb E[R_t-R_{t-1}]\le\mathbb E g(Y_{t+L})\le\mathbb E g(Z_t)
=\mathbb E[(w_0(t)+V(t+n)-V(t+L))^+]\le\mathbb E[V(t)-V(t+L)].$}\] Indeed \(V(t)\) dominates both \(V(t+L)\) and the packing starting at \(t\) followed by an optimum from \(t+n\). Summing leaves
\(\mathbb E W_N-\mathbb E V(1)\le\sum_{t=1}^{\min(L,T)}\mathbb E V(t)\). Use \(V(t)\le V(1)\) and \(\mathbb E V(1)=f_n(T;x)\), then divide by \(N\) and apply Lemma 6.2(1). \(\square\)

\textbf{Lemma 6.4 (Shelf-life scaling at zero lead time, C4).} For integers \(m\ge1\), \(L\ge0\), \(n=m+L\), \(S\ge0\), \(N\ge m\) and \(N'=N+L\lfloor N/m\rfloor\), \[\adjustbox{max width=\linewidth}{$\displaystyle f_m(N-m+1;S)\le f_n(N'-n+1;S+L\mu),\qquad m e_m(S)\le n e_n(S+L\mu).$}\]

\emph{Proof.} Draw \(N'\) independent demands. Keep the indices \(\psi(u)=u+L\lfloor(u-1)/m\rfloor\), \(1\le u\le N\). This inserts \(L\) independent padding demands after each complete block of \(m\) kept demands. Extend the formula for
\(\psi\) to all positive integers, so \(\psi(s+m)=\psi(s)+n\). For every \(s\le N-m+1\), the interval \([\psi(s),\psi(s+m)-1]\) ends by \(N'\) because \(\psi(N+1)=N'+1\). It contains exactly the images of \(s,\ldots,s+m-1\) among the kept
indices, plus \(L\) padding indices. Starts separated by \(m\) or more map to starts separated by at least \(n\).

Choose an optimal packing using only the kept demands, breaking ties deterministically. Its image is feasible for the longer horizon. Conditional on the kept demands, each selected window at level \(S+L\mu\) has expected weight equal to the
original weight at level \(S\). The longer optimum dominates that image pathwise. Take expectations, then divide by \(N\) and use \(N'/N\to n/m\). This compares two immediate-replenishment benchmarks. It does not replace the
positive-lead-time policy in Lemma 6.3. \(\square\)

\subsection{6.3 Quantile Coupling and Completion of Theorem 4}\label{quantile-coupling-and-completion-of-theorem-4}

Set \(n := L + m\) and \(c_{L,m} := L+1\). By Lemma 2.3(3) and Lemma 6.3 (and \(C(\mathrm{PIL}(0)) = p\mu \le G(x)\) for \(x \le L\mu\)), for every \(x \ge 0\):
\[\adjustbox{max width=\linewidth}{$\displaystyle \inf_{S \ge 0} C(\mathrm{PIL}(S)) \le C(\mathrm{PIL}((x - L\mu)^+)) \le G(x) + w\,c_{L,m}\,e_n(x). \tag{6.2}$}\] Fix any admissible policy \(\pi\), any \(N > n\), and \(M := N - n + 1\). Let
\(\nu_M(B) := \frac{1}{M}\sum_{t=1}^M \mathbb{P}(X_t^{\mathrm{IP}} \in B)\) with CDF \(F(x) := \nu_M([0, x])\) and left-continuous quantile \(q(u) := \inf\{x \ge 0 : F(x) \ge u\}\) (\(u \in (0, 1)\)). Then \(q\) is nondecreasing, pushes
Lebesgue measure on \((0, 1)\) forward to \(\nu_M\), and satisfies \(\nu_M([q(u), \infty)) \ge 1 - u\).

Set \(b_0 := 1 - e^{-1} \in (0, 1)\). Averaging (6.2) at \(x = q(u)\) over \(u \in (0, b_0)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Holding and lost sales):} Since \(G \ge 0\), Lemma 2.4(1) and \(E_r \le H_r\) give
  \[\adjustbox{max width=\linewidth}{$\displaystyle \frac{1}{b_0}\int_0^{b_0} G(q(u))\,du \le \frac{1}{b_0 M}\sum_{t=1}^M \mathbb{E}[G(X_t^{\mathrm{IP}})] \le \frac{L+1}{b_0 M}\sum_{r=1}^N \mathbb{E}[h H_r + p L_r].$}\]
\item
  \emph{(Expiration):} For each \(u \in (0, b_0)\), the random set \(A_M(u) := \{t \in [1, M] : X_t^{\mathrm{IP}} \ge q(u)\}\) is adapted. By Lemma 2.4(3), \(\sum_{r=1}^N E_r \ge W_n^{\mathrm{start}}(A_M(u); q(u))\) pointwise, so Lemma
  6.2(2) yields \[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{r=1}^N \mathbb{E}[E_r] \ge e_n(q(u))\,M\,\nu_M([q(u), \infty)) \ge (1 - u)M\,e_n(q(u)).$}\] As \(\int_0^{b_0}(1-u)^{-1}\,du=-\ln(1-b_0)=1\),
  \[\adjustbox{max width=\linewidth}{$\displaystyle \frac{w(L+1)}{b_0}\int_0^{b_0}e_n(q(u))\,du\le\frac{L+1}{b_0 M}\sum_{r=1}^N\mathbb E[w E_r].$}\]
\end{enumerate}

Adding the bounds and taking \(\liminf_{N\to\infty}\) with \(N/M\to1\) gives the factor \((L+1)/b_0\). Section 6.1 supplies the other term of \(\Gamma\). Finally \(e>\sum_{j=0}^9 1/j!=98641/36288\), so \(e/(e-1)<98641/62353<1.5820\).
\(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{7. When Positive Demand Clears the Stock}\label{when-positive-demand-clears-the-stock}

Let \(L\ge1\), \(m\ge2\), \(n=L+m\), \(x=S+L\mu\) and \(T=N-n+1\ge1\). Define \[\adjustbox{max width=\linewidth}{$\displaystyle B_N(x)=\max_{\substack{\mathcal A\subseteq[1,T]\\m\text{-separated}}}\sum_{s\in\mathcal A}w_0(s).$}\] Here the weight spans \(n\) periods, while consecutive
starts need only be \(m\) periods apart. Two questions remain open for general demand laws: \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb E W_N\stackrel{?}{\le}\mathbb E B_N(x)\tag{B}$}\] \[\adjustbox{max width=\linewidth}{$\displaystyle \overline W(S)\stackrel{?}{\le}\frac{n}{m}e_n(x).\tag{R}$}\]

\textbf{Proposition 7.1 (C4).} Both inequalities hold if \(\mathbb P(0<D<x)=0\). In particular, (B) is an equality for every horizon when \(L=1\), \(D\in\{0,1\}\) and \(S=\mathbb P(D=0)\).

\emph{Proof.} Put \(z=\mathbb P(D=0)\) and \(A_k=\sum_{j=0}^{k-1}z^j\). By Lemma 2.3(1) every positive demand clears the stock. An order survives unchanged for \(j<m\) demand periods precisely on a run of \(j\) zeros if the order is
positive. The order is independent of demands from its arrival onward. Hence for \(a_t=\mathbb E q_t\) (zero for \(t\le0\)), Lemma 2.2 gives \[\adjustbox{max width=\linewidth}{$\displaystyle \sum_{j=0}^{m-1}z^j a_{t-j}=\mathbb E Y_{t+L}=S,\qquad
\mathbb E E_{t+n-1}=z^m a_t\quad(t\ge1).$}\] Subtract \(z\) times the preceding equation for \(t\ge2\). Thus \(a_t=S b_t\), where \(b_t=0\) for \(t\le0\), \(b_1=1\), and \(b_t=1-z+z^m b_{t-m}\) for \(t\ge2\).

Only all-zero windows can have positive benchmark weight, and each has weight \(x\). Within each run of zeros choose the earliest feasible start and every \(m\)th start thereafter while an entire window fits. This maximizes the count by
earliest-start greedy selection, and windows from distinct runs are already separated. For \(x=0\) the same rule still attains the optimum. Start \(t\) is selected exactly when all demands in \([t,t+n-1]\) vanish and the number of
consecutive zeros immediately before \(t\) is divisible by \(m\). The latter event has probability \(b_t\). At \(t=1\) it is certain. At \(t\ge2\) either the preceding demand is positive or, when \(t>m\), the preceding \(m\) demands are all
zero and the same test holds at \(t-m\). The divisibility test uses only demands before \(t\) and is independent of the window test. Consequently \[\adjustbox{max width=\linewidth}{$\displaystyle \mathbb E W_N=S z^m\sum_{t=1}^T b_t,\qquad
\mathbb E B_N(x)=x z^n\sum_{t=1}^T b_t.$}\] Since \(\mu\ge(1-z)x\), Bernoulli's inequality yields \(S=x-L\mu\le x[1-L(1-z)]\le x z^L\). This proves (B), with equality in the stated binary case.

Summing the first convolution over \(t\le T\) and using \(0\le a_t\le S\) gives \(T^{-1}\sum_{t=1}^T a_t\to S/A_m\). The same convolution applies to the zero-lead-time benchmark at target \(x\) and life \(n\) since it replenishes to \(x\)
each period, giving \(e_n(x)=xz^n/A_n\). Equivalently use the greedy count with spacing \(n\) in place of \(m\). Thus \[\adjustbox{max width=\linewidth}{$\displaystyle \overline W(S)=S z^m/A_m\le x z^n/A_m=(A_n/A_m)e_n(x)\le (n/m)e_n(x),$}\] where the last step uses that the averages
\(A_k/k\) are nonincreasing. This also handles \(z=0,1\) without dividing by a probability. \(\square\)

\textbf{What remains.} If (B) held generally, splitting the ordered starts into \(\lceil n/m\rceil\) residue classes by rank would give \(\overline W(S)\le\lceil n/m\rceil e_n(x)\). For any multiplier \(\kappa>0\) valid for all targets and
demand laws at \((L,m)\), the proof of Section 6.3 with \(b_0=1-\exp(-(L+1)/\kappa)\) gives \[\adjustbox{max width=\linewidth}{$\displaystyle B_{\mathrm{PIL}}(L,m)\le\min\left(L+m,\frac{L+1}{1-\exp(-(L+1)/\kappa)}\right).$}\] Either conjecture would therefore give a relative excess at most
\(O(e^{-L/2})\) for \(m\ge L\). For the supremum over \textbf{all} shelf lives, use \(L+m\) when \(m<\sqrt L\) and \(\kappa\le 2+\sqrt L\) otherwise. Together with Theorem 3 this would imply \(B_{\mathrm{PIL}}(L)=(1+o(1))(L+1)\). This
uniform asymptotic remains open. Extending C2 beyond \((1,2)\) is also open.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{8. Computational Verification Summary}\label{computational-verification-summary}

The \texttt{verification/} directory contains single-threaded, standard-library-only Python scripts checking selected steps and examples (\texttt{OMP\_\allowbreak{}NUM\_\allowbreak{}THREADS=1\ python3\ verification/verify\_\allowbreak{}all.py}):

\begin{itemize}
\tightlist
\item
  \texttt{verify\_\allowbreak{}bs.py} (C1): exact-rational (\texttt{fractions.Fraction}) parameter inequalities for Theorem 1; exact-rational checks of absorption (Step 5) and collapse across \(L \in \{1..4\}, m \in \{2..5\}\) (2,048 cases);
  deterministic \(K\)-step recovery and upper-bound formula checks for \(\mathrm{COP}(1+\delta/m)\) at Theorem 1's actual parameters (including Corollary 1.1 with \(h > 0\), plus an explicit demonstration that \(\mathrm{COP}\) is strictly a
  comparator upper bound and not optimal); and exact stationary-distribution global-balance checks on \(\Omega_K^{\mathrm{FIFO}}\) for the fixed-\((h, w)\) lower-bound remark at \((L,m) \in \{(1,2), (2,2), (1,3)\}\).
\item
  \texttt{verify\_\allowbreak{}cbs.py} (C2): exact-rational parameter inequalities for \(M \in \{10, 20, 50, 100, 1000\}\); exact-rational verification of Lemma 2.4-style invariants and Step 5 absorption, \(\{0,1\}\)-invariance of the 3-cycle, and
  3-step/6-step collapse identities; exact verification of the Step 5 probability-bound inequality; and sample-path verification of Steps 1--4 invariants (explicitly noting that the theorem's own parameter regime has
  \(\epsilon \sim 10^{-11}\), so direct Monte Carlo at Theorem 2's parameters is infeasible and Steps 1--4 rely on the analytic proof).
\item
  \texttt{verify\_\allowbreak{}pil\_\allowbreak{}lower.py} (C3 lower bound): exact-rational parameter inequalities for \(L \in \{1..30\}\) and \(\eta \in \{0.01, 0.1, 0.25\}\) (printing \(\log_{10}(w/p)\) to document the extreme ratio); verification of Part A
  (\(\mathrm{CBS}(B, M)\) integrality, \(X_t^{\mathrm{IP}} \le B\), \(Y_t \le m\), \(E_t = 0\), and the \(\mathcal{E}_v\) block bound); and exact \(2^L\)-path \(\mathrm{PIL}(S)\) evaluation for \(L \in \{1, 2, 3\}\) exercising Cases 1, 2a,
  2b(i)/(ii)/(iii), and 3 (confirming every intermediate bound in Claims A--B and the induction of Sub-case 2b(iii)).
\item
  \texttt{verify\_\allowbreak{}pil\_\allowbreak{}upper.py} (C3 upper bound) certifies the decimal constant by rational arithmetic. Numerical checks cover FIFO trajectories, sampled adapted rules, full binary trees through horizon 14, the quantile integral and a
  small integer-order dynamic program. The last comparison uses a target grid, rounded states, iteration tolerances and a state limit. It is a diagnostic only.
\item
  \texttt{verify\_\allowbreak{}expiry.py} (C4) uses rational arithmetic throughout. It enumerates 6,662 paths across 16 trees, testing the potential endpoints, pointwise bounds, convex-order expectation step and finite-horizon conclusion. Where positive
  demand clears stock it checks the order recurrence, both packing formulas and the rate comparison, including six binary equality cases. Eight padding cases check the image of a chosen optimum conditionally for each original sequence,
  including \(m=1\) and \(L=0\).
\end{itemize}

The proofs establish the universal statements. These finite checks neither certify all inputs nor settle the two open inequalities.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{References}\label{references}

\begin{itemize}
\tightlist
\item
  Bu, J., X. Gong, X. Chao. 2023. Asymptotic optimality of base-stock policies for perishable inventory systems. \emph{Management Science} 69(2):846--864.
\item
  Bu, J., X. Gong, X. Chao. 2024. Asymptotic scaling of optimal cost and asymptotic optimality of base-stock policy in several multidimensional inventory systems. \emph{Operations Research} 72(5):1765--1774.
\item
  Bu, J., X. Gong, H. Yin. 2026. Managing perishable inventory systems with positive lead times: Inventory position vs.~projected inventory level. \emph{Management Science}, ePub ahead of print, \texttt{doi:10.1287/mnsc.2023.03801}.
\item
  Chao, X., X. Gong, C. Shi, H. Zhang. 2015. Approximation algorithms for perishable inventory systems. \emph{Operations Research} 63(3):585--601.
\item
  Chao, X., X. Gong, C. Shi, C. Yang, H. Zhang, S. X. Zhou. 2018. Approximation algorithms for capacitated perishable inventory systems with positive lead times. \emph{Management Science} 64(11):5038--5061.
\item
  Fries, B. E. 1975. Optimal ordering policy for a perishable commodity with fixed lifetime. \emph{Operations Research} 23(1):46--61.
\item
  Goldberg, D., D. Katz-Rogozhnikov, Y. Lu, M. Sharma, M. Squillante. 2016. Asymptotic optimality of constant-order policies for lost sales inventory models with large lead times. \emph{Mathematics of Operations Research} 41(3):898--913.
\item
  Hu, M. 2026a. A 1.932 guarantee for \((r, Q)\) policies in continuous-review lost-sales inventory systems. Working paper, \texttt{arXiv:2610.34576}.
\item
  Hu, M. 2026b. A 1.543 guarantee for base-stock policies in perishable inventory systems. Working paper, \texttt{arXiv:2612.23335v1} (14 December 2026).
\item
  Huh, W. T., G. Janakiraman, J. A. Muckstadt, P. Rusmevichientong. 2009. Asymptotic optimality of order-up-to policies in lost sales inventory systems. \emph{Management Science} 55(3):404--420.
\item
  Janakiraman, G., S. Seshadri, J. G. Shanthikumar. 2007. A comparison of the optimal costs of two canonical inventory systems. \emph{Operations Research} 55(5):866--875.
\item
  Levi, R., G. Janakiraman, M. Nagarajan. 2008. A 2-approximation algorithm for stochastic inventory control models with lost sales. \emph{Mathematics of Operations Research} 33(2):351--374.
\item
  Nahmias, S. 1975. Optimal ordering policies for perishable inventory---II. \emph{Operations Research} 23(4):735--749.
\item
  van Jaarsveld, W., J. Arts. 2024. Projected inventory-level policies for lost sales inventory systems: Asymptotic optimality in two regimes. \emph{Operations Research} 72(5):1790--1805.
\item
  Xin, L. 2021. Technical note: Understanding the performance of capped base-stock policies in lost-sales inventory models. \emph{Operations Research} 69(1):61--70.
\item
  Xin, L. 2022. 1.79-approximation algorithms for continuous review single-sourcing lost-sales and dual-sourcing inventory models. \emph{Operations Research} 70(1):111--128.
\item
  Xin, L., D. A. Goldberg. 2016. Optimality gap of constant-order policies decays exponentially in the lead time for lost sales models. \emph{Operations Research} 64(6):1556--1565.
\item
  Zhang, C., T. Ayer, C. C. White III. 2023. Truncated balancing policy for perishable inventory management: Combating high shortage penalties. \emph{Manufacturing \& Service Operations Management} 25(6):2352--2370.
\end{itemize}

\end{document}